\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,bm,mathrsfs}
\usepackage{microtype}
\usepackage{array,booktabs,longtable}
\usepackage{enumitem}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage{needspace,xurl}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{positioning}
\usepackage[colorlinks=true,allcolors=blue,linktoc=page,bookmarksdepth=3]{hyperref}
\DeclareUnicodeCharacter{220E}{\ensuremath{\square}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2081}{\ensuremath{{}_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{{}_2}}
\newcommand{\proofend}{{\unskip\nobreak\hfil\penalty50\hskip1em\null\nobreak\hfil$\square$\parfillskip=0pt\finalhyphendemerits=0\par}\addvspace{6pt plus 2pt minus 1pt}}
\setlist{topsep=4pt plus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\makeatletter\AtBeginDocument{\typeout{GEOM \the\paperwidth\space\the\paperheight\space\the\textwidth\space\the\textheight\space\the\oddsidemargin\space\the\topmargin}\typeout{GEOH \the\headheight\space\the\headsep}\typeout{GEOB \the\baselineskip\space\f@size}}\makeatother
\providecommand{\tightlist}{}

\makeatletter
\newcommand{\leadspace}[1]{\par\if@nobreak\else\addvspace{#1}\fi\noindent}  
\makeatother
\newcommand{\statement}{\leadspace{9pt plus 2pt minus 1pt}}
\newcommand{\runin}{\leadspace{6pt plus 2pt minus 1pt}}

\newcommand{\contentsgap}{\par\addvspace{6pt}}
\makeatletter
\newcommand{\paperpart}[1]{\par\Needspace{17\baselineskip}\addvspace{26pt plus 6pt}{\centering\phantomsection\normalfont\LARGE\bfseries #1\par}\addcontentsline{toc}{paperpart}{#1}\nobreak\vspace{14pt}\@nobreaktrue}
\newcommand*{\l@paperpart}[2]{\par\addvspace{6pt}{\noindent\bfseries #1\nobreak\hfill\nobreak\hb@xt@\@pnumwidth{\hss #2}\par}\nobreak}
\newcommand{\toclevel@paperpart}{1}
\makeatother
\let\plaintexttt\texttt
\renewcommand{\texttt}[1]{{\upshape\plaintexttt{#1}}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus.2ex}{\normalfont\Large\bfseries\raggedright\hyphenpenalty=10000 }}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.25ex\@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}{\normalfont\large\bfseries\raggedright\hyphenpenalty=10000 }}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}{-3.25ex\@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}{\normalfont\normalsize\bfseries\raggedright\hyphenpenalty=10000 }}
\renewcommand*{\l@section}{\@dottedtocline{1}{0pt}{0pt}}
\makeatother
\AtBeginDocument{\setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{7pt plus 2pt minus 2pt}\setlength{\belowdisplayshortskip}{9pt plus 2pt minus 3pt}}  
\AtBeginDocument{\setlength{\LTcapwidth}{\textwidth}\setlength{\LTpre}{10pt plus 2pt minus 2pt}\setlength{\LTpost}{10pt plus 2pt minus 2pt}}
\AtBeginDocument{\lineskiplimit=1.5pt\lineskip=1.5pt}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\DeclareUnicodeCharacter{2032}{\ensuremath{'}}
\DeclareUnicodeCharacter{2033}{\ensuremath{''}}
\begin{document}
\hypersetup{pdftitle={Abstract Physics V: Arithmetic Field Theory},pdfauthor={Zhoumin Xie}}
\title{Abstract Physics V: Arithmetic Field Theory}
\author{Zhoumin Xie\\[2pt] \normalsize Independent Researcher\\ \normalsize ORCID: 0000-0002-9361-1358}
\date{January 3, 2027\\[2pt] \normalsize Version 1.0}
\maketitle
\begin{abstract}
Starting from actions carried out in succession and a test of outcomes, we construct sites (valid classes of histories with the same future) and ask how a field between two histories that end at the same site is detected. For values in an abelian group \(B\), a reading \(h\) of valid histories with \(h(\epsilon)=0\) is the path sum of a unique edge field exactly when each admissible one-step increment depends only on the site and the step. The strength of the field measures the failure of that sum to depend only on the terminal site; it vanishes on all pairs of parallel valid histories exactly for differences of labels. Differences of parallel executable histories from the start generate the integral cycles \(Z\) of the graph of sites, and fields modulo relabeling are exactly the additive maps on \(Z\). For a selection of comparisons with boundary span \(R\subseteq Z\), restriction from \(\operatorname{Hom}(Z,B)\) to \(\operatorname{Hom}(R,B)\) describes the attainable strengths and the flat field classes, which are the additive maps on \(Z/R\); a current is the boundary of a face chain exactly when every flat field with values in \(\mathbb Q/\mathbb Z\) reads zero on it. We give a criterion of detection for arbitrary abelian values, with explicit forms for \(\mathbb Q/\mathbb Z\) and, on finitely many edges, for \(\mathbb Z\); the finite integer criterion for a potential; and an example with infinitely many comparisons in which every finite part is solvable and the whole is not. For commuting bijective marks the orbit of a preparation is the group of integer displacements modulo the returns. Labels on the displacements whose increments along returns do not depend on the base point are classified, modulo labels of the orbit, by additive maps on the returns, and every field of zero strength on the elementary squares of the orbit of finitely many marks arises from such a label. Periods are also constructed for counts that need not be reversible. On the free lattice of finitely many marks the complex of differences is exact in every positive degree, and every conserved current of finite support is the boundary of a chain of elementary squares.

Ordered (non-commuting) values are treated in parallel: with walks from a root to every vertex, ordered fields modulo changes of frame are the homomorphisms of the group of loops into the group of values, modulo conjugation. For a given response law we state when a source has a solution and when integer fields have a minimum. An integer field together with a chosen phase gives a comparison whose loss of information we determine exactly; with further inputs, which we name, we obtain distances from site readings, restrictions on matched counts across a comparison, and normalized matrix readings; distances and the phases of elementary squares are constructed from one integer field. Statements with an identifier in brackets are verified in Lean 4 with the standard axioms; models marked ``computed'' or ``in words'', and immediate consequences drawn in the text, are not separate formal statements.
\end{abstract}
\clearpage

{\small\tableofcontents}
\clearpage

\section*{1.\quad Introduction}
\addcontentsline{toc}{section}{1. Introduction}

The two core forms of Abstract Physics are
\[AG\doteq BG,\quad A\ne B\qquad(\text{Principle 1}),\qquad\qquad\mathcal L(X)+\mathcal R(X^2)=K\qquad(\text{Principle 2}).\]

Papers~I--IV develop them for given operands. This paper starts before operands are identified. Its data are \emph{actions} that can be carried out in succession and a \emph{test} that gives the outcome of a history or marks it as failed. The test and succession determine the sites and the effective actions. To study fields we add, as specified in each section, edge readings, compatible readings of histories or of comparisons, or ordered transports. The integers, finite sets and words used in proofs are tools of reasoning; whether a system distinguishes them is proved case by case.

A protocol (a history) is a finite word in the elementary actions, written in the order of execution; \(\epsilon\) is the empty protocol; failure persists under extension. With \(B\) an abelian group of additive values, the four forms of the theory are
\[\begin{aligned}
&\textbf{Distinction:}&& u\sim v\iff\forall w,\ o(uw)=o(vw);\\
&&& p\equiv q\iff\forall u,w,\ o(upw)=o(uqw);\\
&\textbf{Comparison:}&& \partial_1 e=[t(e)]-[s(e)],\qquad \partial_2(p,q)=c(p)-c(q),\qquad \partial_1\partial_2=0;\\
&\textbf{Field:}&& F(p,q)=A(c(p))-A(c(q))\ \text{(values in }B),\\
&&& W(p,q)=U(q)^{-1}U(p)\ \text{(ordered values)};\\
&\textbf{Orbit:}&& \pi(m)=\pi(n)\iff m-n\in L .
\end{aligned}\]

Here \(e\) is an edge from the site \(s(e)\) to the site \(t(e)\); \(c(p)\) is the sum of the edges traversed by \(p\); in the forms Comparison and Field \(p,q\) are parallel (same source, same target); the form Orbit is for commuting bijective marks, \(\pi(m)\) being the preparation reached by the integer displacement \(m\) (inverse steps included) and \(L\) the subgroup of returns. Edge readings \(A\) and transports \(U\) are additional data.

The organizing statement is the following. Let \(Z=\ker\partial_1\) be the cycles of the graph of sites and \(R=\operatorname{im}\partial_2\subseteq Z\) the span of the boundaries of a selected family of comparisons. Fields modulo relabeling are \(\operatorname{Hom}(Z,B)\). Restriction
\[\operatorname{Hom}(Z,B)\longrightarrow\operatorname{Hom}(R,B)\]
has as image the attainable strengths and as kernel the flat field classes, which are the additive maps on \(Z/R\); and a current is the boundary of a face chain exactly when every flat field with values in \(\mathbb Q/\mathbb Z\) reads zero on it (\hyperlink{st.I}{\textcolor{black}{Main~theorem~I}}, Section~5). When all comparisons of executable histories from the start are admitted, \(R=Z\).

\emph{\hyperlink{st.II}{\textcolor{black}{Main~theorem~II}}} (Section~7): the repetitions of one total step from a preparation are all different or are given by an index and a period; for commuting bijective marks two displacements reach the same preparation exactly when they differ by a return. On such an orbit the fields of zero strength on the elementary squares, modulo relabeling, are \(\operatorname{Hom}(L,B)\) (Theorems~\hyperlink{st.7.6}{\textcolor{black}{7.6}} and \hyperlink{st.7.7}{\textcolor{black}{7.7}}), and on the free lattice the complex of differences is exact in every positive degree. Section~8 gives the ordered counterpart: with walks from a root to every vertex, fields modulo changes of frame are the homomorphisms of the group of loops into the group of values, modulo conjugation (\hyperlink{st.8.6}{\textcolor{black}{Theorem~8.6}}). Section~9 treats a given response law: when a source has a solution, and what changes for integer fields. \emph{\hyperlink{st.III}{\textcolor{black}{Main~theorem~III}}} (Section~10) is not one reconstruction theorem: it consists of an exact result on the phase reading of an integer field and of separate results on matched counts and on normalized matrix readings, whose further inputs are named; \hyperlink{st.10.9}{\textcolor{black}{Proposition~10.9}} constructs distances and phases of elementary squares from one field. Section~12 gives models for the conditions and the exact condition under which readings along executable histories fill their coset (\hyperlink{st.12.1}{\textcolor{black}{Theorem~12.1}}). The published papers are~\cite{ref1,ref2,ref3,ref4,ref5}; the manuscript from which this paper is developed is~\cite{ref6}.

\runin
\textbf{The graph of the theory.} The sites are the \emph{valid} classes and the edges the \emph{admissible} steps (the valid graph \(\Gamma\)). The larger graph \(\bar\Gamma\) that keeps the class of failed histories is an auxiliary device; statements on it are marked, and the two differ (\hyperlink{st.4.8}{\textcolor{black}{Example~4.8}}).

\runin
\textbf{What is not claimed.} The selection of comparisons, the group of values, the marks, a response law, a phase, site readings with their weights, two conditions with their comparison and labels, ports, complex coefficients and smooth structure are inputs. No comparison with observation is made. The two principles are not premises of the statements; Section~11 says where instances of them occur.

\section*{2.\quad Histories, tests and sites}
\addcontentsline{toc}{section}{2. Histories, tests and sites}

\runin
\textbf{Data.} A set of elementary actions; protocols are finite words, \(uv\) meaning ``\(u\), then \(v\)''. A \emph{test} assigns to each protocol an outcome \(o(u)\) or the mark of failure, such that if \(u\) fails then every \(uw\) fails, and \(\epsilon\) does not fail. A protocol is \emph{valid} if it does not fail.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.2.1}{}}Definition~2.1.} \(u\sim v\) (\emph{future equivalence}) if \(o(uw)=o(vw)\) for every \(w\), failure counting as an outcome. \(p\equiv q\) (\emph{equivalence of actions}) if \(o(upw)=o(uqw)\) for all \(u,w\). The class of \(u\) under \(\sim\) is \([u]\). In \hyperlink{st.2.1}{\textcolor{black}{Definition~2.1}} and \hyperlink{st.2.2}{\textcolor{black}{Proposition~2.2}} all protocols and all classes are meant, the failure class included.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.2.2}{}}Proposition~2.2} {[}\hyperlink{id.T0.1}{\textcolor{black}{T0.1}}{]}. \(\sim\) is an equivalence and \(u\sim v\) implies \(uw\sim vw\); hence \(R_p[u]=[up]\) is a well-defined map of all classes. \(\equiv\) is an equivalence and a two-sided congruence. \(R_{pq}=R_q\circ R_p\), and \(R_p=R_q\) exactly when \(p\equiv q\).

\runin
\emph{Proof.} Substituting \(ww'\) for the continuation gives stability. Prefixing and suffixing are absorbed into the two contexts, and appending \(pq\) appends \(p\) before \(q\). \(R_p=R_q\) says \(up\sim uq\) for all \(u\), which is the definition of \(p\equiv q\).\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.2.3}{}}Definition~2.3 (the two graphs).} Validity is a property of the class, and a prefix of a valid protocol is valid {[}\hyperlink{id.T0.2}{\textcolor{black}{T0.2}}{]}. All failed protocols form one class. \(\bar\Gamma\) (\emph{the total quotient}) has as vertices all classes and as edges the pairs \(([u],a)\), from \([u]\) to \([ua]\). \(\Gamma\) (\emph{the valid graph}) has as vertices the valid classes~--- the \emph{sites}~--- and as edges the pairs \(([u],a)\) with \(ua\) valid~--- the \emph{admissible steps}. \(\Gamma\) is the graph of the theory. Both are rooted at the start \([\epsilon]\): every class is reached by a protocol, every site by a valid protocol, all of whose steps are admissible. On sites \(R_p\) is a partial map, defined at \([u]\) when \(up\) is valid.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.2.4}{}}Proposition~2.4} {[}\hyperlink{id.T0.2}{\textcolor{black}{T0.2}}{]}. \(p\equiv q\) exactly when \(up\sim uq\) for every \emph{valid} \(u\): equality of the partial maps on the sites, domains included, is equality of the maps on all classes.

\runin
\emph{Proof.} For a failed prefix both continuations fail.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.2.5}{}}Proposition~2.5 (minimality)} {[}\hyperlink{id.T0.3}{\textcolor{black}{T0.3}}{]}. Consider a deterministic realization: states, a start, a transition for every elementary action, and an outcome (or failure) of every state, with failure persistent and the start not failed, which gives the outcome of every protocol. The map \(\operatorname{run}(u)\mapsto[u]\) from the reachable states to the classes is well defined and onto, and it is the only map \(\pi\) with \(\pi(\operatorname{run}(u))=[u]\) for all \(u\).

\runin
\emph{Proof.} Equal reached states have equal futures; every class has a protocol; reachability gives uniqueness.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.2.6}{}}Proposition~2.6 (where Principle 1 is met)} {[}\hyperlink{id.T0.4}{\textcolor{black}{T0.4}}{]}. An instance at the site of \(u\) is a pair \(p,q\) with \(up,uq\) valid, \(p\not\equiv q\) and \(up\sim uq\): two different effective actions of the test that agree at that site. Different words with \(p\equiv q\) are not an instance.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.2.7}{}}Proposition~2.7 (certification)} {[}\hyperlink{id.T15.3}{\textcolor{black}{T15.3}}{]}. Write \(u\sim_k v\) if no continuation of length at most \(k\) separates \(u\) and \(v\). If \(\sim_k\) implies \(\sim_{k+1}\) for all pairs, then \(\sim_k\) is \(\sim\). If there are finitely many classes (the failure class counted), say \(n\), then \(\sim_{n-1}\) is \(\sim\).

\runin
\emph{Proof.} A stable partition stays stable, by removing the first letter of a continuation. Each strict refinement increases the number of blocks, which is at most \(n\).\proofend

Agreement up to a length does not by itself certify equivalence: if the outcome says whether at least two actions were carried out, \(\epsilon\sim_0a\) and \(\epsilon\not\sim a\). Without finitely many classes no length need suffice (in words): for one action with outcome ``the length is a power of two'' and \(m<n\), choose \(2^r>\max(m,n-m)\) and append \(2^r-m\) letters; the first length becomes \(2^r\) and the second lies strictly between \(2^r\) and \(2^{r+1}\); yet a fixed depth \(k\) admits at most \(2^{k+1}\) strings of answers, so two different lengths agree to that depth.

\section*{3.\quad Counting}
\addcontentsline{toc}{section}{3. Counting}

For one elementary action \(a\) write \(a^n\) for \(n\) repetitions. On the words of one letter, succession adds lengths; \emph{batch substitution} (every step of a word replaced by a second word) multiplies them and is commutative {[}\hyperlink{id.T1.1a}{\textcolor{black}{T1.1a}}{]}; and if \(a^m\equiv a^{m'}\) then \(a^{mn}\equiv a^{m'n}\) for every \(n\) {[}\hyperlink{id.T1.2a}{\textcolor{black}{T1.2a}}{]}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.3.1}{}}Theorem~3.1 (kinds of count)} {[}\hyperlink{id.T1.3}{\textcolor{black}{T1.3}}{]}. Either \(a^m\equiv a^n\) only for \(m=n\) (\emph{faithful counting}), or there are an index \(h\ge0\) and a period \(p>0\) such that \(a^m\equiv a^n\) exactly when \(m=n\), or \(m,n\ge h\) and \(m\equiv n \pmod p\).

\runin
\emph{Proof.} If there is a collision, take the least second index \(h+p\) of a collision and its earlier partner \(h\). Every \(m\ge h\) reduces to \(h+((m-h)\bmod p)\), and the earlier representatives are distinct.\proofend

If \(h>0\) cancellation fails: \(a^{h-1}\) and \(a^{h-1+p}\) differ and become equal after one more step {[}\hyperlink{id.T1.3b}{\textcolor{black}{T1.3b}}{]}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.3.2}{}}Corollary~3.2} {[}\hyperlink{id.T6.1ip}{\textcolor{black}{T6.1i′}}{]}. An equivalence on the natural numbers that is compatible with addition is equality or is given by an index and a period. Hence for one total step \(T\) (every repetition is defined) and a preparation \(x_0\), the repetitions \(T^mx_0\) are all different, or coincide exactly by an index and a period.

\hyperlink{st.3.1}{\textcolor{black}{Theorem~3.1}} is on equality of actions; \hyperlink{st.3.2}{\textcolor{black}{Corollary~3.2}} on equality at one preparation. A step that fixes \(x_0\) and exchanges two other preparations has period one at \(x_0\) and period two as an action.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.3.3}{}}Proposition~3.3 (readings of a count)} {[}\hyperlink{id.T1.6}{\textcolor{black}{T1.6}}{]}. Let \(f\) be an additive reading with values in a group and \((h+p)\,a=h\,a\). Then \(p\,f(a)=0\): the image of \(a\) has order dividing the period, and the index is not seen. Conversely, for \(g\) in a commutative group with \(p\,g=0\), \(n\mapsto n\,g\) is well defined on the count with index \(h\) and period \(p\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.3.4}{}}Proposition~3.4} {[}\hyperlink{id.T1.4}{\textcolor{black}{T1.4}}{]}. All rearrangements of every word act equally exactly when every two elementary actions commute as effective actions.

\runin
\emph{Proof.} Adjacent exchanges give sufficiency; two-letter words give necessity.\proofend

For a reading assumed invariant only under the exchanges that stay among the valid words, equal multiplicities force equal readings for every such reading exactly when each set of valid words of equal multiplicities is connected by such exchanges (in words; values in a group with more than one element: on a set that is not connected, a reading that is constant on each component separates two words). Among the prefixes of \(abc\) and \(cba\) no exchange of different letters stays valid, and the two full words have equal multiplicities (computed).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.3.5}{}}Proposition~3.5 (formal signed counts)} {[}\hyperlink{id.T1.5}{\textcolor{black}{T1.5}}, \hyperlink{id.T1.7}{\textcolor{black}{T1.7}}{]}. The group of differences of a commutative monoid consists of pairs with \((a,b)\sim(c,d)\) when \(a+d+t=c+b+t\) for some \(t\); two elements of the monoid have the same image in it exactly when they become equal after adding a common element. For a homomorphism \(\pi\) of formal signed counts into an abelian group, \(\pi(m)=\pi(n)\) exactly when \(m-n\in\ker\pi\).

The negatives of formal signed counts need not be executable. For counts with a transient the identifications are not given by a subgroup of differences in this way (Section~7.6).

\section*{4.\quad The field}
\addcontentsline{toc}{section}{4. The field}

In this section \(B\) is an abelian group, protocols \(u,v\) are valid, and an appended letter is admissible, unless a statement says ``on \(\bar\Gamma\)''. A \emph{field} is a function \(A\) on the edges of \(\Gamma\) with values in \(B\). The \emph{path reading} of a valid protocol is the sum of \(A\) over its edges, so \(I_A(\epsilon)=0\) and \(I_A(ua)=I_A(u)+A([u],a)\). A \emph{label} is a function \(l\) on the sites; its \emph{difference} is the field \((d_0l)([u],a)=l([ua])-l([u])\); replacing \(A\) by \(A+d_0l\) is a \emph{relabeling}; a field of the form \(d_0l\) is \emph{removable}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.1}{}}Theorem~4.1 (recognition of a field)} {[}\hyperlink{id.T2.7}{\textcolor{black}{T2.7}}{]}. Let \(h\) be a reading of valid protocols with \(h(\epsilon)=0\). There is a field \(A\) with \(h=I_A\) on valid protocols exactly when
\[h(ua)-h(u)=h(va)-h(v)\qquad\text{whenever }u\sim v\text{ and }ua,va\text{ are valid}.\]
The field is then unique on the admissible steps.

\runin
\emph{Proof.} If \(h=I_A\) the increment is \(A([u],a)\). Conversely put \(A([u],a)=h(ua)-h(u)\); the condition makes it well defined, and summing along the prefixes of \(u\) gives \(h(u)\). Uniqueness: every admissible step is the last step of a valid protocol.\proofend

The condition can be tested on \(h\) without knowing \(A\), and it is not automatic: on one site with one action, \(h(a^n)=n^2\) has increments \(1,3,5,\dots\) (computed). The same statement holds on \(\bar\Gamma\) with all protocols and letters {[}\hyperlink{id.T2.1}{\textcolor{black}{T2.1}}{]}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.2}{}}Definition~4.2.} For valid \(u\sim v\) (two histories ending at the same site) the \emph{strength} of the comparison is \(F(u,v)=I_A(u)-I_A(v)\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.3}{}}Theorem~4.3 (zero strength)} {[}\hyperlink{id.T2.7}{\textcolor{black}{T2.7}}{]}. \(F(u,v)=0\) for all valid \(u\sim v\) exactly when \(A\) is removable on \(\Gamma\).

\runin
\emph{Proof.} If all strengths vanish put \(l([u])=I_A(u)\). Conversely the sum telescopes.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.4}{}}Theorem~4.4 (what comparisons know)} {[}\hyperlink{id.T2.7}{\textcolor{black}{T2.7}}{]}. Two fields have the same strength on every pair of valid \(u\sim v\) exactly when they differ by a relabeling.

\runin
\emph{Proof.} Apply \hyperlink{st.4.3}{\textcolor{black}{Theorem~4.3}} to the difference of the fields.\proofend

So a field is known to the readings that are unchanged by relabeling only through comparisons.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.5}{}}Theorem~4.5 (a field from comparison data)} {[}\hyperlink{id.T2.6}{\textcolor{black}{T2.6}}{]}. Let \(K(u,v)\) be given for all valid \(u\sim v\), with \(K(u,v)+K(v,w)=K(u,w)\) and \(K(ua,va)=K(u,v)\) for common admissible extensions. Then \(K\) is the strength of a field, unique modulo relabeling by \hyperlink{st.4.4}{\textcolor{black}{Theorem~4.4}}.

\runin
\emph{Proof.} Choose a valid representative \(p_x\) of each site and put \(h(u)=K(u,p_{[u]})-K(\epsilon,p_{[\epsilon]})\). Then \(h(\epsilon)=0\), the first law gives \(h(u)-h(v)=K(u,v)\), and the second makes the increments of \(h\) depend only on the site. Apply \hyperlink{st.4.1}{\textcolor{black}{Theorem~4.1}}.\proofend

The hypotheses are on \emph{all} comparisons; for a selection they can be too weak (Section~6).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.6}{}}Theorem~4.6 (the record)} {[}\hyperlink{id.T2.3}{\textcolor{black}{T2.3}}{]}. Add the accumulated reading \(I_A(u)\) to the outcome of each valid protocol, leaving failure unchanged. For valid \(u\): \(u\) and \(v\) are equivalent in the recorded test exactly when \(u\sim v\) and \(F(u,v)=0\). Hence (an immediate consequence) the projection of the recorded sites onto the sites is injective exactly when all strengths between valid parallel histories vanish.

\runin
\emph{Proof.} Equal recorded futures give equal present records and equal base futures; conversely these persist along every continuation, because the increments coincide.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.7}{}}Proposition~4.7.} A test \emph{refines} another on the same actions if its future equivalence is contained in the other's.

(a) {[}\hyperlink{id.T2.3d}{\textcolor{black}{T2.3d}}{]} (formal statement on \(\bar\Gamma\); on \(\Gamma\) it follows from (b), since \(F_{\rho\circ A}=\rho\circ F_A\)). The record of \(A\) refines the record of \(\rho\circ A\) for every additive \(\rho\); the record of the field whose value on an edge is that edge, in the free abelian group on the edges, refines the record of every field.

(b) {[}\hyperlink{id.T2.3e}{\textcolor{black}{T2.3e}}{]}. For valid \(u\), recorded equivalence for \(A\) implies recorded equivalence for \(A'\) exactly when \(F_A(u,v)=0\) implies \(F_{A'}(u,v)=0\) for valid \(u\sim v\). This does not make \(A'\) an additive function of \(A\): on one loop the integer values \(2\) and \(1\) give the same partition, and no additive map of the integers sends \(2\) to \(1\).

(c) {[}\hyperlink{id.T2.4}{\textcolor{black}{T2.4}}{]}. Let \(p,q\) be words with \(p\equiv q\) in the base test, \(up\) valid and \(F(up,uq)\ne0\). Then \(p\not\equiv q\) in the recorded test, while \(up\sim uq\) in the base test. This is an instance of Principle 1 for the recorded actions, with the equality taken after the record is forgotten; in the recorded test itself \(up\) and \(uq\) are not equivalent.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.8}{}}Example~4.8 (the two graphs differ)} {[}\hyperlink{id.T2.7}{\textcolor{black}{T2.7}}{]}. Let only \(\epsilon\) be valid, with one action \(a\). \(\bar\Gamma\) has a loop at the failure class. The field on \(\bar\Gamma\) with value \(0\) on the edge from the start and \(1\) on the loop has zero strength on every pair of valid protocols, and \(F(a,aa)=-1\) on \(\bar\Gamma\). On \(\Gamma\) there is no such edge. A statement on \(\bar\Gamma\) is not by itself a statement on \(\Gamma\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.4.9}{}}Example~4.9 (the grid)} {[}\hyperlink{id.T2.X3}{\textcolor{black}{T2.X3}}{]}. Two commuting actions; the outcome is the pair of counts; \(h(\epsilon)=0\) and \(h(u)=1\) if the first step of \(u\) is of the first kind, \(0\) otherwise. It is a field; its strength on the elementary square at the start is \(1\); it is not a function of the outcome.

\section*{5.\quad Cycles, comparisons and the first main theorem}
\addcontentsline{toc}{section}{5. Cycles, comparisons and the first main theorem}

\runin
\textbf{Chains.} For a graph with vertices \(V\) and edges \(E\) let \(C_0=\mathbb Z^{(V)}\), \(C_1=\mathbb Z^{(E)}\) (finitely supported), \(\partial_1e=[t(e)]-[s(e)]\), and \(Z=\ker\partial_1\) the \emph{cycles}. A field \(A:E\to B\), of arbitrary support, extends additively to \(C_1\); \((d_0l)(c)=l(\partial_1c)\). For a directed path \(p\), \(c(p)\in C_1\) is the sum of its edges and \(\partial_1c(p)=[\text{end}]-[\text{start}]\). A \emph{comparison} is a pair of parallel directed paths; its boundary is \(\partial_2(p,q)=c(p)-c(q)\in Z\). For a selected family of comparisons (\emph{faces}) let \(C_2\) be free on it and \(R=\partial_2C_2\subseteq Z\). A \emph{face assignment} is a function on the selection; the \emph{strength} of \(A\) is the face assignment \(d_1A:f\mapsto A(\partial_2f)\). \(A\) is \emph{flat} (for the selection) if \(d_1A=0\). A \emph{current} is an element of \(C_1\); it is \emph{conserved} if it lies in \(Z\) and \emph{sourced} if it lies in \(R\).

A chain of edges is zero exactly when every integer field reads zero on it, and every field with values modulo \(m\) reads zero on it exactly when every coefficient is divisible by \(m\) {[}\hyperlink{id.T3.3}{\textcolor{black}{T3.3}}{]}. So an identity between chains (such as \(\partial_1\partial_2=0\), or the vanishing of the boundary of a relation among faces) is established by testing all integer fields; tests modulo two establish it only up to even coefficients (an immediate consequence).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.5.1}{}}Theorem~5.1 (fields modulo relabeling are the additive maps on cycles)} {[}\hyperlink{id.T3.5}{\textcolor{black}{T3.5}}, \hyperlink{id.T4.3}{\textcolor{black}{T4.3}}{]}. Let the graph have a root \(o\) and, for each vertex \(x\), a chain \(p_x\) with \(\partial_1p_x=[x]-[o]\). Then (a) \(A\) vanishes on \(Z\) exactly when \(A\) is removable; (b)~two fields agree on \(Z\) exactly when they differ by a relabeling; (c)~every additive map \(\lambda:Z\to B\) is the restriction of a field.

\runin
\emph{Proof.} A difference of a label vanishes on cycles because \((d_0l)(z)=l(\partial_1z)\). For an edge \(e:x\to y\) put \(z_e=p_x+e-p_y\in Z\). For \(z=\sum n_ee\in Z\) the balance at each vertex cancels the chosen chains: \(z=\sum n_ez_e\). So \(A(e)=\lambda(z_e)\) extends \(\lambda\); if \(A\) vanishes on \(Z\) then \(A(e)=A(p_y)-A(p_x)\); (b)~follows by subtraction.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.5.2}{}}Theorem~5.2 (comparisons reach the cycles)} {[}\hyperlink{id.T3.6b}{\textcolor{black}{T3.6b}}, \hyperlink{id.T2.7}{\textcolor{black}{T2.7}}{]}. If every vertex is reached from the root by a \emph{directed} path, every cycle is an integer combination of boundaries of comparisons of directed paths from the root. On the valid graph \(\Gamma\): every cycle is an integer combination of boundaries of comparisons of equivalent valid protocols; hence a field has zero strength on all these comparisons exactly when it vanishes on \(Z(\Gamma)\).

\runin
\emph{Proof.} With directed \(p_x\), the cycle \(z_e\) is the boundary of the comparison of ``\(p_x\), then \(e\)'' with \(p_y\).\proofend

``Reach'' means integral span; a single cycle need not be one comparison. In the graph with one arrow from each of two sources to each of two sinks there are no two different parallel directed paths, and the alternating sum of the four edges is a cycle (computed). A root is sufficient, not necessary: with two parallel edges from each of two vertices to a third, no vertex reaches every vertex, and the two differences of parallel edges span \(Z\) (in words). A minimal family {[}\hyperlink{id.T3.6c}{\textcolor{black}{T3.6c}}{]}: if the chosen chains \(p_x\) avoid a set \(N\) of edges and \(z_e=0\) for the edges outside \(N\), the cycles \(z_e\), \(e\in N\), are a basis of \(Z\)~--- they span, and a combination of them that vanishes has all coefficients zero; so no proper subfamily spans. If every vertex is reached by a directed path such chains exist and are directed paths (in words: \(p_o=0\), and for every other vertex \(x\) an edge \(e_x\) into \(x\) from a vertex one step nearer to the root, \(p_x=p_y+e_x\); \(N\) is the set of the other edges), so the \(z_e\) are boundaries of comparisons.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.I}{}}Main~theorem~I} {[}\hyperlink{id.MT-Ip}{\textcolor{black}{MT-I′}}, \hyperlink{id.MT-Ipp}{\textcolor{black}{MT-I″}}{]}. On the valid graph \(\Gamma\) of a test (and on every graph with a root and chains \(p_x\) as in \hyperlink{st.5.1}{\textcolor{black}{Theorem~5.1}}), for a selection of comparisons with boundary span \(R\subseteq Z\) and any abelian group \(B\):

\begin{enumerate}
\renewcommand{\labelenumi}{(\arabic{enumi})}
\tightlist
\item
  two fields have the same readings on \(Z\) exactly when they differ by a relabeling, and every additive map on \(Z\) is the system of readings of a field: fields modulo relabeling are \(\operatorname{Hom}(Z,B)\);
\item
  a face assignment \(F\) is the strength of a field exactly when there is an additive map \(\varphi\) on \(Z\) with \(F(f)=\varphi(\partial_2f)\) for every selected face;
\item
  a field is flat exactly when its reading vanishes on the selected boundaries;
\item
  a chain \(J\) lies in \(R\) exactly when every flat field with values in \(\mathbb Q/\mathbb Z\) reads zero on \(J\).
\end{enumerate}

\runin
\emph{Proof.} (1) is \hyperlink{st.5.1}{\textcolor{black}{Theorem~5.1}}; (2) follows from its part (c); (3) is the definition; (4) is \hyperlink{st.6.5}{\textcolor{black}{Theorem~6.5}}(a).\proofend

In terms of the restriction \(\operatorname{Hom}(Z,B)\to\operatorname{Hom}(R,B)\) (immediate consequences): a face assignment determines a map on \(R\) exactly when it vanishes on every face chain with zero boundary (in particular faces with the same boundary have the same value); with that identification the attainable strengths are the image of the restriction; its kernel, the flat classes, is \(\operatorname{Hom}(Z/R,B)\); a conserved current \(J\) pairs with the flat classes through its class \(J+R\). With all comparisons of valid protocols from the start, \(R=Z\) (\hyperlink{st.5.2}{\textcolor{black}{Theorem~5.2}}): Theorems~\hyperlink{st.4.1}{\textcolor{black}{4.1}}--\hyperlink{st.4.4}{\textcolor{black}{4.4}} give recognition and uniqueness, and \hyperlink{st.4.5}{\textcolor{black}{Theorem~4.5}} reconstructs a field from the full table of comparisons.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.5.3}{}}Proposition~5.3 (what the selection decides).} For a fixed \(B\), flatness is strictly weaker than removability exactly when \(\operatorname{Hom}(Z/R,B)\ne0\) (an immediate consequence of \hyperlink{st.I}{\textcolor{black}{Main~theorem~I}}). On a ring of three edges with no comparison selected, the field with value \(1\) on one edge is flat and has reading \(1\) on the cycle {[}\hyperlink{id.T4.1}{\textcolor{black}{T4.1}}, \hyperlink{id.T4.2}{\textcolor{black}{T4.2}}{]}. The condition depends on \(B\): on one loop compared twice (Section~6) \(R\ne Z\), and every flat integer field is removable (computed). If, for an additive boundary map, every pair of chains with the same boundary is admitted as a comparison, every cycle is the boundary of a comparison {[}\hyperlink{id.T3.10}{\textcolor{black}{T3.10}}{]}; this is exactness by construction and says nothing on a given family of executable comparisons.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.5.4}{}}Proposition~5.4 (symmetries and values)} {[}\hyperlink{id.T3.4}{\textcolor{black}{T3.4}}, \hyperlink{id.T4.7}{\textcolor{black}{T4.7}}, \hyperlink{id.T3.9}{\textcolor{black}{T3.9}}{]}. An \emph{incidence symmetry} \(\sigma\) (maps of vertices and of edges commuting with source and target) carries chains compatibly with \(\partial_1\), and \((\sigma^*A)(c)=A(\sigma_*c)\); it carries relabelings to relabelings; if \(\sigma_*\partial_2f=\partial_2f'\) for selected faces \(f,f'\) then \(d_1(\sigma^*A)(f)=d_1A(f')\). For an additive map \(\rho\) of the values, \((\rho\circ A)(c)=\rho(A(c))\). For a field with values in a commutative monoid, carried into its group of differences, the strength of a comparison is zero exactly when the two readings become equal after a common addition.

\section*{6.\quad Potentials, sources and detection}
\addcontentsline{toc}{section}{6. Potentials, sources and detection}

\runin
\textbf{The inverse problem.} Given a face assignment \(F\) on a selection, is there a field with strength \(F\)? There are two steps: \(F\) must vanish on every relation among the selected boundaries (it then defines \(\varphi:R\to B\)), and \(\varphi\) must extend to \(C_1\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.6.1}{}}Theorem~6.1} {[}\hyperlink{id.T4.5a}{\textcolor{black}{T4.5a}}, \hyperlink{id.T4.5c}{\textcolor{black}{T4.5c}}{]}. A strength vanishes on every face chain with zero boundary. For \(B=\mathbb Q/\mathbb Z\) this is the only condition.

\runin
\emph{Proof.} Vanishing on relations defines a homomorphism \(R\to\mathbb Q/\mathbb Z\), which extends to \(C_1\) because \(\mathbb Q/\mathbb Z\) is divisible.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.6.2}{}}Theorem~6.2 (finite integer criterion)} {[}\hyperlink{id.T4.6}{\textcolor{black}{T4.6}}{]}. Let \(d\) be the strength map from integer fields on finitely many edges to integer face assignments, and let \(U\), \(V\) be invertible integer changes of coordinates of the face assignments and of the fields such that \(UdV\) is diagonal: on the faces \(i\) with factor \(s_i\ne0\) it multiplies a coordinate by \(s_i\), each such face having its own coordinate, and on the other faces it is zero. Then \(F\) is a strength exactly when \(s_i\) divides \((UF)_i\) for every \(i\) (for \(s_i=0\): \((UF)_i=0\)).

For finitely many faces such changes of coordinates exist by the normal form of integer matrices, which is not reproved here. The two obstructions are different. On one loop \(e\) with the comparison of two traversals against the empty path, \(\partial_2f=2e\); there is no relation, and \(F(f)=1\) has the rational potential \(1/2\) and no integer potential {[}\hyperlink{id.T4.5b}{\textcolor{black}{T4.5b}}{]}. In general, if \(\partial_2c=n\,b\) for an edge chain \(b\), then \(n\) divides \((d_1A)(c)\) for every integer field \(A\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.6.3}{}}Theorem~6.3 (infinitely many comparisons)} {[}\hyperlink{id.T4.8}{\textcolor{black}{T4.8}}{]}. Let integers \(a_n\) (\(n\ge0\)) be sought with \(a_n-2a_{n+1}=F_n\), where \(F_n=1\) for even \(n\) and \(0\) for odd \(n\). For every \(k\) there is a solution of the equations with \(n<k\); there is no solution of all of them.

\runin
\emph{Proof.} Solve backwards from \(k\). A solution of all gives \(3a_0+1=4^m(3a_{2m}+1)\) for every \(m\); \(3a_0+1\) is not zero and is divisible by every power of four.\proofend

Reading (in words): one vertex with loops \(e_0,e_1,\dots\), the comparisons of \(e_n\) with two traversals of \(e_{n+1}\), a field \(a\) having strength \(a_n-2a_{n+1}\) on them. There is no relation among these comparisons, and each finite part passes the criterion of \hyperlink{st.6.2}{\textcolor{black}{Theorem~6.2}}; so for infinitely many comparisons relations and single divisibilities do not suffice.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.6.4}{}}Theorem~6.4 (sources and conservation)} {[}\hyperlink{id.T5.1}{\textcolor{black}{T5.1}}, \hyperlink{id.T5.3}{\textcolor{black}{T5.3}}{]}. A sourced current is conserved. The coupling \(A(J)\) with integer fields is unchanged by every relabeling exactly when \(J\) is conserved. There is a face chain \(c\) with \(A(J)=(d_1A)(c)\) for all integer fields \(A\) exactly when \(J\) is sourced. No dynamics is used.

\runin
\emph{Flow across a cut} {[}\hyperlink{id.T3.11}{\textcolor{black}{T3.11}}{]}. On finitely many edges, for a current \(J\) with values in an abelian group and a finite set \(S\) of vertices, the sum over \(S\) of the divergences (at a vertex: what arrives minus what leaves) is the flow into \(S\) minus the flow out of \(S\); the edges inside \(S\) cancel. For a current conserved at every vertex of \(S\) the two flows are equal; conservation at the vertices of \(S\) only leaves inflow and outflow across its boundary free.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.6.5}{}}Theorem~6.5 (detection)} {[}\hyperlink{id.T3.7}{\textcolor{black}{T3.7}}, \hyperlink{id.T5.4}{\textcolor{black}{T5.4}}, \hyperlink{id.T5.4b}{\textcolor{black}{T5.4b}}, \hyperlink{id.T5.3p}{\textcolor{black}{T5.3′}}{]}. (a)~For any subgroup \(R\subseteq C_1\): \(J\in R\) exactly when every field with values in \(\mathbb Q/\mathbb Z\) that vanishes on \(R\) vanishes on \(J\). (b)~For finitely many edges: every \emph{integer} field that vanishes on \(R\) vanishes on \(J\) exactly when some nonzero multiple of \(J\) lies in \(R\). (c)~For any \(B\): the coupling with \(J\) depends on the field only through its strength exactly when every flat field with values in \(B\) vanishes on \(J\).

\runin
\emph{Proof.} Flat fields are the additive maps \(C_1/R\to B\). (a)~A nonzero class is sent to a nonzero element of \(\mathbb Q/\mathbb Z\) on the subgroup it generates (\(1/n\) for order \(n\), \(1/2\) for infinite order), and the map extends by divisibility. (b)~The quotient is finitely generated; the integer maps kill exactly its elements of finite order. (c)~Subtract two fields of equal strength.\proofend

So for values in \(\mathbb Q/\mathbb Z\) ``the coupling depends only on the strength'' is the same as ``the current is sourced''; for integer values \emph{on finitely many edges} it is the same as ``a nonzero multiple is sourced''. On the loop compared twice the current \(e\) is conserved, not sourced, and invisible to flat integer fields. On infinitely many edges (b) can fail (in words): in the graph of \hyperlink{st.6.3}{\textcolor{black}{Theorem~6.3}} every flat integer field is zero, so the coupling with \(e_0\) is determined by the strength, and no nonzero multiple of \(e_0\) is sourced.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.6.6}{}}Theorem~6.6 (operator form)} {[}\hyperlink{id.T5.5}{\textcolor{black}{T5.5}}, \hyperlink{id.T5.6}{\textcolor{black}{T5.6}}{]}. For finitely many additive maps \(D_i\) of an abelian group and arrays \(G_{ij}=-G_{ji}\) with \(G_{ii}=0\), the source \(J_j=\sum_iD_iG_{ij}\) satisfies \(\sum_jD_jJ_j=0\) for all such arrays exactly when the \(D_i\) commute pairwise. For the labels, fields, face assignments of a graph with selected faces and a fourth group of values on selected relations, with maps \(d_0,d_1,d_2\) in succession, the operator on their sum that acts by \(d_k\) on the \(k\)-th and by zero on the last has square zero exactly when \(d_1d_0=0\) and \(d_2d_1=0\).

\section*{7.\quad Orbits, lattices and periods}
\addcontentsline{toc}{section}{7. Orbits, lattices and periods}

\subsection*{7.1\quad The orbit of commuting bijective marks}
\addcontentsline{toc}{subsection}{7.1 The orbit of commuting bijective marks}

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.1}{}}Theorem~7.1} {[}\hyperlink{id.T6.1iii}{\textcolor{black}{T6.1iii}}, \hyperlink{id.T6.2}{\textcolor{black}{T6.2}}, \hyperlink{id.T6.1c}{\textcolor{black}{T6.1c}}{]}. Let an abelian group \(M\) of displacements act on the preparations; choose a preparation \(x_0\) and let \(L\) be its stabilizer (the \emph{returns}). Then \(m\,x_0=n\,x_0\) exactly when \(m-n\in L\); the orbit of \(x_0\) is in bijection with \(M/L\); the action is free at \(x_0\) exactly when \(L=0\). Finitely many pairwise commuting bijections are the marked steps of an action of \(\mathbb Z^d\).

For finitely generated \(M\), \(M/L\) is a free part of finite rank times a finite sum of cyclic groups of prime power order {[}\hyperlink{id.T6.3}{\textcolor{black}{T6.3}}{]} (an instance of the structure theorem of finitely generated abelian groups). Models (in words): for two marks with \(T_2=T_1^2\) and the orbit of \(x_0\) under \(T_1\) infinite, \(L\) is generated by \((-2,1)\); for one mark that is a three-cycle, \(L=3\mathbb Z\). Conversely {[}\hyperlink{id.T6.2c}{\textcolor{black}{T6.2c}}{]}, if a bijection \(\beta\) of \(\mathbb Z^d\) onto a set carries each marked increment to the marked step, \(\beta(m+e_i)=T_i\beta(m)\), then the steps are bijective and commute. With \hyperlink{st.7.1}{\textcolor{black}{Theorem~7.1}}: bijective commuting steps, one orbit and no nonzero return characterize the marked free lattice (an immediate consequence).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.2}{}}Theorem~7.2 (steps that need not commute)} {[}\hyperlink{id.T6.1ii}{\textcolor{black}{T6.1ii}}, \hyperlink{id.T6.1iip}{\textcolor{black}{T6.1ii′}}{]}. Bijections are the marked steps of an action of the free group on the marks, and the orbit is in bijection with the cosets of the stabilizer. For a group acting on the left, \(ghx=hgx\) exactly when \(h^{-1}g^{-1}hg\) fixes \(x\). The actions of any two elements commute at every point of the orbit of \(x_0\) exactly when every conjugate of every commutator fixes \(x_0\).

Commutation at one preparation is weaker: \(g=(0\,1\,2\,3)\) and \(h=(2\,3)\) commute at \(0\) and not at \(1\) (computed).

\subsection*{7.2\quad The complex of commuting differences}
\addcontentsline{toc}{subsection}{7.2 The complex of commuting differences}

Let \(D_i\) be commuting additive maps of an abelian group \(M\), indexed by a linearly ordered set of marks; for marked commuting steps \(T_i\) and functions \(f\) on the preparations, \(D_if=f\circ T_i-f\). A \emph{cochain} assigns an element of \(M\) to each finite set of marks, and
\[(d\omega)(S)=\sum_{i\in S}(-1)^{\#\{j\in S:\,j<i\}}\,D_i\,\omega(S\setminus\{i\}).\]

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.3}{}}Theorem~7.3} {[}\hyperlink{id.T6.4b}{\textcolor{black}{T6.4b}}, \hyperlink{id.T6.4}{\textcolor{black}{T6.4}}, \hyperlink{id.T6.5}{\textcolor{black}{T6.5}}{]}. \(d\circ d=0\) in all degrees. On a one-element set \(d\omega\) is the difference of the label \(\omega(\emptyset)\); on \(\{i,j\}\), \(i<j\), it is the strength \(F_{ij}=D_iA_j-D_jA_i\) of \(A_k=\omega(\{k\})\) on the \emph{elementary square} of the marks \(i,j\). In particular the strength of differences of one label is zero, the strength is unchanged by \(A_i\mapsto A_i+D_il\), and \(D_iF_{jk}+D_jF_{ki}+D_kF_{ij}=0\).

\runin
\emph{Proof.} In \((dd\omega)(S)\) the two orders of removing two marks \(i<j\) have opposite signs, because removing \(i\) lowers by one the number of marks below \(j\); the \(D\) commute. The cancellation is term by term, so no division by two is used.\proofend

Commutation is needed for the invariance: for additive maps \(D_i,D_j\) that need not commute, the replacement \(A_k\mapsto A_k+D_kl\) changes \(D_iA_j-D_jA_i\) by \((D_iD_j-D_jD_i)\,l\) {[}\hyperlink{id.T6.4c}{\textcolor{black}{T6.4c}}{]}.

\subsection*{7.3\quad Potentials along a free mark}
\addcontentsline{toc}{subsection}{7.3 Potentials along a free mark}

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.4}{}}Theorem~7.4} {[}\hyperlink{id.T6.8}{\textcolor{black}{T6.8}}{]}. Let \(i_0\) be a least mark and \(P\) a map with \(D_{i_0}P=\mathrm{id}\). Put \((h\omega)(T)=P\,\omega(T\cup\{i_0\})\) if \(i_0\notin T\) and \(0\) otherwise. Then \((dh\omega)(S)=\omega(S)\) for every \(S\ni i_0\). If moreover \(d\omega=0\), the remainder \(\eta=\omega-dh\omega\) vanishes on the sets that contain \(i_0\) and satisfies \(D_{i_0}\eta(S)=0\) on the others.

\runin
\emph{Proof.} In \((dh\omega)(S)\), \(S\ni i_0\), only the removal of \(i_0\) contributes, with sign \(+1\). For closed \(\omega\), \(\eta\) is closed; apply \(d\eta=0\) to \(S\cup\{i_0\}\).\proofend

Applied to one mark after another, with right inverses \(P_i\) that satisfy \(P_i0=0\) and keep the kernels of the other \(D_j\), the reduction gives exactness: for finitely many marks every closed cochain that vanishes on the empty set is \(d\theta\) (remove a mark \(k\): the remainder vanishes on the sets that contain \(k\), is closed, vanishes on the empty set and has values in \(\ker D_k\), which the other differences and their right inverses keep; by induction it is \(d\theta'\) with \(\theta'\) of values in \(\ker D_k\) and zero on the sets that contain \(k\), and \(\theta=h\omega+\theta'\)); in particular on \(\mathbb Z^d\), with the coordinate differences and values in any abelian group, in every positive degree {[}\hyperlink{id.T6.8}{\textcolor{black}{T6.8}}{]}. \hyperlink{st.7.4}{\textcolor{black}{Theorem~7.4}} itself, applied once, is a reduction, not exactness: the remainder need not vanish, even on a free lattice. On \(\mathbb Z^2\), in degree one, with \(P\) the primitive that vanishes at \(0\), the cochain \((\omega_0,\omega_1)=(0,1)\) is closed, \(h\omega=0\), and \(\omega=d\,l\) with \(l(x,y)=y\) (computed).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.5}{}}Theorem~7.5 (free lattice)} {[}\hyperlink{id.T6.6c}{\textcolor{black}{T6.6c}}, \hyperlink{id.T6.8}{\textcolor{black}{T6.8}}{]}. Let \(d\) be finite, let \(D_i\) be the difference along the \(i\)-th coordinate of \(\mathbb Z^d\), and let functions on \(\mathbb Z^d\) be of arbitrary support, with values in any abelian group. (a)~An edge field \((A_i)\) with \(D_iA_j=D_jA_i\) for all marks \(i,j\) (zero strength on every elementary square) is the difference of a label: \(A_i=D_il\). (b)~For \(d=2\) every face assignment is the strength of an edge field.

\runin
\emph{Proof.} (a) By induction on the set of marks, proving more: if the field is unchanged along further marks, so is the label. Let \(k\) be a mark and \(l_0\) the primitive of \(A_k\) along \(k\) that vanishes where the coordinate \(k\) is zero; then \(D_kl_0=A_k\). The remainder \(\eta_i=A_i-D_il_0\) on the other marks has zero strength, and \(D_k\eta_i=D_kA_i-D_iA_k=0\): it is unchanged along \(k\). By induction \(\eta_i=D_il_1\) with \(l_1\) unchanged along \(k\), and \(l=l_0+l_1\). (b)~Take \(A_0=0\) and for \(A_1\) a primitive of \(F\) along the first mark.\proofend

Along a mark with a return, a function that is a difference along that mark has sum zero over the points of the return {[}\hyperlink{id.T6.8}{\textcolor{black}{T6.8}}{]}; so (b) can fail when every mark has returns (on a torus the total of a face assignment must vanish), and (a) fails on a ring of \(N\) edges, where a constant field \(b\) with \(Nb\ne0\) has a nonzero period. For three or more marks (b) must be restricted to closed assignments: on \(\mathbb Z^3\), \(F_{12}=x_3\), \(F_{13}=F_{23}=0\) violates the cyclic identity of \hyperlink{st.7.3}{\textcolor{black}{Theorem~7.3}} (computed). With that restriction it holds for any finite number of marks: an antisymmetric face assignment \(F_{ij}\) on \(\mathbb Z^d\) with \(F_{ii}=0\) and \(D_iF_{jk}+D_jF_{ki}+D_kF_{ij}=0\) is the strength of an edge field, \(F_{ij}=D_iA_j-D_jA_i\) {[}\hyperlink{id.T6.8}{\textcolor{black}{T6.8}}{]} (proof as for (a): for a mark \(k\) take \(A_k=0\) and the primitives \(A_i=P_kF_{ki}\); the remainder is closed and unchanged along \(k\)). On the chain side, by \hyperlink{st.6.5}{\textcolor{black}{Theorem~6.5}}(a) and part (a) with values in \(\mathbb Q/\mathbb Z\) (a flat field is the difference of a label and reads zero on every cycle): every conserved current of finite support on \(\mathbb Z^d\) is the boundary of a finitely supported chain of elementary squares {[}\hyperlink{id.T6.8}{\textcolor{black}{T6.8}}{]}.

\subsection*{7.4\quad Periods on a quotient lattice}
\addcontentsline{toc}{subsection}{7.4 Periods on a quotient lattice}

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.6}{}}Theorem~7.6 (labels)} {[}\hyperlink{id.T6.6b}{\textcolor{black}{T6.6b}}{]}. Let \(L\) be a subgroup of an abelian group \(M\) and \(l:M\to B\) a label such that, for \(r\in L\), \(l(m+r)-l(m)\) does not depend on \(m\). Then (a) \(\varphi(r)=l(m+r)-l(m)\) is additive on \(L\); (b)~every additive \(\varphi:L\to B\) occurs; (c)~\(\varphi=0\) exactly when \(l\) is a label of the orbit \(M/L\); (d)~two such labels have the same \(\varphi\) exactly when they differ by a label of the orbit.

\runin
\emph{Proof.} (a) \(l(m+r+r')-l(m)=[l(m+r+r')-l(m+r)]+[l(m+r)-l(m)]\). (b)~Choose a representative \(s(\bar m)\) of each class and put \(l(m)=\varphi(m-s(\bar m))\); then \(l(m+r)-l(m)=\varphi(r)\). No divisibility of \(B\) and no complement of \(L\) is needed, because \(l\) need not be additive (\(M=\mathbb Z\), \(L=2\mathbb Z\), \(\varphi(2)=1\): \(l(m)=\lfloor m/2\rfloor\)). (c)~\(\varphi=0\) says that \(l\) is constant on classes. (d)~Apply (c) to the difference.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.7}{}}Theorem~7.7 (fields)} {[}\hyperlink{id.T6.6d}{\textcolor{black}{T6.6d}}{]}. Let \(L\subseteq\mathbb Z^d\) be a subgroup, \(d\) finite, and let \((A_i)\) be an edge field on \(\mathbb Z^d\) that is unchanged by \(L\) (a field on the marked orbit \(\mathbb Z^d/L\), pulled back; marked edges that coincide on the orbit are kept distinct) with zero strength on every elementary square. Then it is the difference of a label \(l\) as in \hyperlink{st.7.6}{\textcolor{black}{Theorem~7.6}}: there is an additive \(\varphi:L\to B\) with \(l(m+r)-l(m)=\varphi(r)\).

\runin
\emph{Proof.} By \hyperlink{st.7.5}{\textcolor{black}{Theorem~7.5}}(a) there is \(l\). For \(r\in L\), \(m\mapsto l(m+r)-l(m)\) has zero differences along every mark, because the field is unchanged by \(r\); a function on \(\mathbb Z^d\) unchanged by every step is constant.\proofend

Consequently (an immediate consequence of Theorems~\hyperlink{st.7.6}{\textcolor{black}{7.6}} and \hyperlink{st.7.7}{\textcolor{black}{7.7}}): the fields of zero square strength on the marked orbit, modulo relabeling of the orbit, correspond to the additive maps \(L\to B\)~--- the label of a field is determined up to a constant, relabeling of the orbit changes it by a label of the orbit, and conversely the differences of a label as in \hyperlink{st.7.6}{\textcolor{black}{Theorem~7.6}} are unchanged by \(L\) and have zero square strength. ``Zero strength'' is on the elementary squares only: on a three-cycle of one mark there is no square, and the field with value \(1\) on one edge has period \(1\). For protocols with commuting elementary actions in which equivalent protocols are rearrangements of each other (counts without inverses), zero strength on the elementary faces holds exactly for removable fields {[}\hyperlink{id.T6.6a}{\textcolor{black}{T6.6a}}{]} (no protocol fails in such a test, so \(\bar\Gamma=\Gamma\)).

\subsection*{7.5\quad Main~theorem~II}
\addcontentsline{toc}{subsection}{7.5 Main~theorem~II}

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.II}{}}Main~theorem~II} {[}\hyperlink{id.MT-II}{\textcolor{black}{MT-II}}, \hyperlink{id.MT-IIp}{\textcolor{black}{MT-II′}}{]}. Three statements hold.

\begin{enumerate}
\renewcommand{\labelenumi}{(\arabic{enumi})}
\tightlist
\item
  For one total step and a preparation, the repetitions are all different or coincide exactly by an index and a period (\hyperlink{st.3.2}{\textcolor{black}{Corollary~3.2}}).
\item
  For an abelian group of displacements, two displacements lead from a preparation to the same preparation exactly when their difference is a return, and the action is free there exactly when there is no nonzero return (\hyperlink{st.7.1}{\textcolor{black}{Theorem~7.1}}).
\item
  Finitely many pairwise commuting bijections are the marked steps of an action of \(\mathbb Z^d\), bijections in general of the free group, and \(ghx=hgx\) exactly when \(h^{-1}g^{-1}hg\) fixes \(x\) (\hyperlink{st.7.2}{\textcolor{black}{Theorem~7.2}}).
\end{enumerate}

The three clauses are a conjunction: the step of~(1) and the displacements of~(2) are not related to each other by the statement. The periods of Sections~7.4 and 7.6 are not part of it.

\subsection*{7.6\quad Counts that need not be reversible}
\addcontentsline{toc}{subsection}{7.6 Counts that need not be reversible}

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.8}{}}Theorem~7.8} {[}\hyperlink{id.T6.9}{\textcolor{black}{T6.9}}{]}. Let the counts be a submonoid \(N\) of a commutative group and let \(\sim\) be a congruence on \(N\): an equivalence with \(m\sim n\), \(m'\sim n'\) \(\Rightarrow\) \(m+m'\sim n+n'\) (nothing is required outside \(N\), and \(\sim\) need not be cancellative). Then (a) the differences \(m-n\) of identified counts form a subgroup \(L\). Let \(h:N\to B\), \(B\) abelian, satisfy \(h(m+k)-h(n+k)=h(m)-h(n)\) whenever \(m\sim n\) and \(k\in N\). Then (b) \(h(m)-h(n)\), for \(m\sim n\), depends only on \(m-n\), and (c) it is additive: for \(m\sim n\) and \(m'\sim n'\), \(h(m+m')-h(n+n')=[h(m)-h(n)]+[h(m')-h(n')]\). (d)~Every additive map on \(L\) is obtained from such a reading.

\runin
\emph{Proof.} (a) Differences add by the congruence; negatives by symmetry. (b)~If \(m-n=m'-n'\) then \(m+n'=m'+n\); translate the first pair by \(n'\) and the second by \(n\). (c)~Insert \(h(n+m')\). (d)~As in \hyperlink{st.7.6}{\textcolor{black}{Theorem~7.6}}(b), with representatives of the classes modulo \(L\).\proofend

The count with index \(2\) and period \(3\) on the natural numbers is such a congruence; it is not cancellative (\(5\sim2\), \(3\not\sim0\)), and \(3\in L\) although no positive count is identified with \(0\). The theorem assumes a reading of counts. For a field on marked steps, let now the \emph{counts} be the classes of words in the marks under the congruence generated by a set of relations (pairs of words)~--- they are counts in the sense of \hyperlink{st.7.8}{\textcolor{black}{Theorem~7.8}} only if they commute and embed in a commutative group~--- and let the value of the field on a step depend on the count only.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.7.9}{}}Theorem~7.9 (descent along relations)} {[}\hyperlink{id.T6.9}{\textcolor{black}{T6.9}}{]}. The readings of such a field, begun at the empty word, agree on every two words of one count (two words identified by the congruence) exactly when, for every generating relation \((r,s)\) and every word \(u\), the readings of \(ur\) and \(us\) agree (zero strength on every translated relation). The reading is then a function of the count.

\runin
\emph{Proof.} By induction on the generation of the congruence: for \(urw\) and \(usw\) the readings up to \(ur\) and \(us\) agree by hypothesis, and the readings of \(w\) begun after \(ur\) and after \(us\) agree because the field depends on the count only.\proofend

For the relations \(ab=ba\) these are the elementary squares. \hyperlink{st.7.9}{\textcolor{black}{Theorem~7.9}} gives a function of the count; when different counts are identified at a site, the periods are those of \hyperlink{st.7.8}{\textcolor{black}{Theorem~7.8}} applied to that function. The squares do not suffice in general: for the marks \(2\) and \(3\) in the natural numbers (relations: the two marks commute, and three steps of \(2\) equal two steps of \(3\)) with constant readings \(1\), three steps of \(2\) and two steps of \(3\) have readings \(3\) and \(2\) (in words).

\section*{8.\quad Ordered values}
\addcontentsline{toc}{section}{8. Ordered values}

Let the values lie in a group \(G\), not assumed commutative. An \emph{ordered field} assigns \(U_e\in G\) to each edge. A \emph{signed walk} may traverse edges backwards, with the inverse value; \(U(w)\) is the product along \(w\), later steps on the left; its chain \(c(w)\in C_1\) is the sum of its edges, an edge traversed backwards counted with the sign \(-1\). A \emph{change of frame} \(H\) (an element of \(G\) at each vertex) replaces \(U_e\) by \(H_{t(e)}U_eH_{s(e)}^{-1}\). For parallel walks, \(W(p,q)=U(q)^{-1}U(p)\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.8.1}{}}Theorem~8.1} {[}\hyperlink{id.T7.1}{\textcolor{black}{T7.1}}, \hyperlink{id.T7.1b}{\textcolor{black}{T7.1b}}, \hyperlink{id.T7.3}{\textcolor{black}{T7.3}}{]}. \(U(pq)=U(q)U(p)\) and \(U(p^{-1})=U(p)^{-1}\); under a change of frame \(W(p,q)\) is conjugated by \(H\) at the source; \(W(q,r)W(p,q)=W(p,r)\). Conversely, let \(W\) be any assignment of elements of \(G\) to the ordered pairs of a nonempty set \(\mathcal P\) with \(W(q,r)W(p,q)=W(p,r)\); then \(W(p,q)=\tilde U(q)^{-1}\tilde U(p)\) for a function \(\tilde U\) on \(\mathcal P\), unique up to a common left factor.

\runin
\emph{Proof of the converse.} Put \(\tilde U(p)=W(p,r)\) for a fixed \(r\).\proofend

The converse is on readings of the members of the family; \(\tilde U\) need not be the transport of an ordered field (one loop \(e\) with the family \(\epsilon,e,ee\) and values \(1,1,-1\); in words). The chains do not determine the transport of a walk: for two loops \(a,b\) at a vertex the walks \(ab\) and \(ba\) have the same chain, and in a model their comparison is not trivial {[}\hyperlink{id.T7.6b}{\textcolor{black}{T7.6b}}{]}. If the values commute, \(W(p,q)\) is the additive strength {[}\hyperlink{id.T7.6a}{\textcolor{black}{T7.6a}}{]}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.8.2}{}}Theorem~8.2 (flat transport)} {[}\hyperlink{id.T7.2}{\textcolor{black}{T7.2}}, \hyperlink{id.T7.4c}{\textcolor{black}{T7.4c}}, \hyperlink{id.T9.6}{\textcolor{black}{T9.6}}{]}. Let a signed walk \(w_x\) lead from a root to every vertex. The following are equivalent: (i)~every closed signed walk has trivial transport; (ii)~there are \(V_x\in G\) with \(U_e=V_{t(e)}V_{s(e)}^{-1}\) for every edge; (iii)~for every edge, \(U(w_{s(e)}\text{, then }e)=U(w_{t(e)})\); (iv)~there are \(\tau_{xy}\in G\) with \(U(p)=\tau_{xy}\) for every signed walk from \(x\) to \(y\), and \(\tau_{yz}\tau_{xy}=\tau_{xz}\), \(\tau_{xx}=1\).

\runin
\emph{Proof.} (i)\(\Rightarrow\)(ii): \(V_x=U(w_x)\). (ii)\(\Rightarrow\)(iv): \(\tau_{xy}=V_yV_x^{-1}\). (iv)\(\Rightarrow\)(i) and (i)\(\Rightarrow\)(iii) are immediate; (iii)\(\Rightarrow\)(ii) with \(V_x=U(w_x)\).\proofend

Directed loops do not suffice: on a directed diamond with values in the nonzero rationals, one edge of value \(2\) and three of value \(1\), there is no directed loop and the two routes differ {[}\hyperlink{id.T7.2}{\textcolor{black}{T7.2}}{]}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.8.3}{}}Theorem~8.3 (ordered fields modulo frames)} {[}\hyperlink{id.T7.5}{\textcolor{black}{T7.5}}{]}. With signed walks \(w_x\) as above put \(H_x=U(w_x)\) and \(K_e=H_{t(e)}^{-1}U_eH_{s(e)}\) (the transport around the loop ``\(w_{s(e)}\), \(e\), \(w_{t(e)}\) back''). Then \(U_e=H_{t(e)}K_eH_{s(e)}^{-1}\), and \(K_e=1\) on every edge with \(U(w_{t(e)})=U_eU(w_{s(e)})\). Two ordered fields differ by a change of frame exactly when their transports around the closed signed walks at the root are conjugate by one element.

\runin
\emph{Proof.} If \(U=H\cdot U'\) take \(g=H_o\). Conversely, with \(g\) given, \(H_x=U(w_x)\,g\,U'(w_x)^{-1}\); the loop of each edge gives \(U_e=H_{t(e)}U'_eH_{s(e)}^{-1}\).\proofend

The walks to every vertex are needed: a loop at a vertex that the root does not reach, with values \(1\) and \(g\ne1\) {[}\hyperlink{id.T7.5}{\textcolor{black}{T7.5}}{]}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.8.4}{}}Theorem~8.4 (closure on a cube)} {[}\hyperlink{id.T7.4}{\textcolor{black}{T7.4}}{]}. Denote by \(U_p(v)\) the value on the edge from the corner \(v\) in the direction \(p\) of a cube, and by \(\ell(v;p,q)=U_p(v)^{-1}U_q(v+p)^{-1}U_p(v+q)U_q(v)\) the loop of the face at \(v\) in the directions \(p,q\). With \(a=U_x(0)\), \(b=U_y(0)\), \(c=U_z(0)\):
\[\big[a^{-1}\ell(x;y,z)\,a\big]\ \ell(0;z,x)^{-1}\ \big[c^{-1}\ell(z;x,y)\,c\big]\ \ell(0;y,z)^{-1}\ \big[b^{-1}\ell(y;z,x)\,b\big]\ \ell(0;x,y)^{-1}=1,\]
where \(\ell(x;y,z)\) is the face at the corner \(0+x\), and so on. Without the conjugations by \(a,b,c\) the product is in general not the identity (computed).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.8.5}{}}Theorem~8.5 (covariant differences)} {[}\hyperlink{id.T7.7}{\textcolor{black}{T7.7}}, \hyperlink{id.T7.8}{\textcolor{black}{T7.8}}{]}. Let \(G\) act by additive automorphisms on an abelian group of values, let sections \(\psi\) be arbitrary functions from the preparations to the values, and for commuting steps \(T_i\) and ordered fields \(U_i\) put \(S_i\psi(x)=U_i(x)^{-1}\psi(T_ix)\), \(D_i=S_i-1\). Then \(S_iS_j\psi(x)=W_{ij}(x)\,S_jS_i\psi(x)\) with \(W_{ij}(x)=U_i(x)^{-1}U_j(T_ix)^{-1}U_i(T_jx)U_j(x)\), and \([D_i,D_j]\psi=(W_{ij}-1)S_jS_i\psi\). If the action is faithful, \([D_i,D_j]\psi(x)=0\) for every section exactly when \(W_{ij}(x)=1\).

\runin
\emph{Proof of the last statement.} The values of \(S_jS_i\psi\) at \(x\) range over all values as \(\psi\) ranges over all sections.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.8.6}{}}Theorem~8.6 (the group of loops; the ordered counterpart of clauses (1) and~(3) of \hyperlink{st.I}{\textcolor{black}{Main~theorem~I}})} {[}\hyperlink{id.T7.5}{\textcolor{black}{T7.5}}, \hyperlink{id.T7.4c}{\textcolor{black}{T7.4c}}{]}. Let the \emph{word} of a signed walk be its transport in the universal ordered field, whose value on an edge is that edge in the free group on the edges. (a)~The transport of every ordered field \(U\) is the image of the word under the homomorphism defined by \(U\). (b)~The words of the closed signed walks at a root form a subgroup \(\Lambda\) of the free group, the \emph{group of loops}, and the transport of \(U\) around loops is a homomorphism \(\Lambda\to G\). (c)~If a signed walk leads from the root to every vertex, every homomorphism \(\Lambda\to G\) is the transport of an ordered field. (d)~For a family \(S\) of loops (selected faces, carried to the root), \(U\) is trivial on \(S\) exactly when its transport is trivial on the normal closure \(N(S)\) of \(S\) in \(\Lambda\); it then factors through \(\Lambda/N(S)\); and if \(N(S)=\Lambda\), \(U\) has trivial transport around every closed signed walk at the root.

\runin
\emph{Proof.} (c) Let \(\ell_e\) be the loop ``\(w_{s(e)}\), \(e\), \(w_{t(e)}\) back''. By \hyperlink{st.8.3}{\textcolor{black}{Theorem~8.3}} for the universal field, the word of a closed walk \(c\) at the root is \(h\,c[\ell]\,h^{-1}\), where \(c[\ell]\) is the product of the \(\ell_e^{\pm1}\) along \(c\) and \(h\) the word of \(w_o\). For a homomorphism \(\psi\) put \(U_e=\psi(h)\psi(\ell_e)\psi(h)^{-1}\). (d)~The kernel of a homomorphism is normal.\proofend

With \hyperlink{st.8.3}{\textcolor{black}{Theorem~8.3}}, if a signed walk leads from the root to every vertex: ordered fields modulo changes of frame correspond to the homomorphisms \(\Lambda\to G\) modulo conjugation, and those trivial on \(S\) to the homomorphisms of \(\Lambda/N(S)\) modulo conjugation (an immediate consequence). This is the ordered form of ``fields modulo relabeling are \(\operatorname{Hom}(Z,B)\), flat classes are \(\operatorname{Hom}(Z/R,B)\)''.

\section*{9.\quad Dynamics}
\addcontentsline{toc}{section}{9. Dynamics}

A response law is an input. Let \(q\) be a symmetric bilinear form on the real edge fields (the \emph{response}) and \(j\) a linear form (the \emph{source}); \(S(a)=\tfrac12q(a,a)-j(a)\). The \emph{field equation} is \(q(a,b)=j(b)\) for all \(b\); the \emph{radical} of \(q\) is \(\{h:q(h,b)=0\ \forall b\}\); \(\operatorname{im}d_0\) is the subspace of differences of labels, and a source is \emph{conserved} if it vanishes on it.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.9.1}{}}Theorem~9.1} {[}\hyperlink{id.T8.1}{\textcolor{black}{T8.1}}, \hyperlink{id.T8.2}{\textcolor{black}{T8.2}}, \hyperlink{id.T8.3}{\textcolor{black}{T8.3}}{]}. (a)~\(S(a+tb)-S(a)=t\,(q(a,b)-j(b))+\tfrac12t^2q(b,b)\). (b)~If \(q\) is positive semidefinite, \(a\) satisfies the field equation exactly when it minimizes \(S\). (c)~If \(\operatorname{im}d_0\) lies in the radical, \(S\) is unchanged by every relabeling exactly when \(j\) is conserved; and if the field equation has a solution, \(j\) is conserved. (d)~Two solutions differ by an element of the radical. (e)~In finite dimension a solution exists exactly when \(j\) vanishes on the radical; and every conserved source has a solution exactly when the radical is contained in \(\operatorname{im}d_0\).

\runin
\emph{Proof.} (a) by expansion; (b)~from (a) with both signs of small \(t\); (e)~by symmetry the image of \(q\) in the dual lies in the annihilator of the radical, and the dimensions agree; the second statement compares annihilators.\proofend

For a network, \(q(a,b)=w(Ca,Cb)\) with \(C=d_1\) the strength map and \(w\) symmetric on the faces: \(\operatorname{im}d_0\) lies in the radical. If \(w\) is definite: the radical is \(\ker C\), two solutions have the same strength, and, in finite dimension, every conserved source has a solution exactly when every flat field is removable {[}\hyperlink{id.T8.I}{\textcolor{black}{T8.I}}, \hyperlink{id.T8.3c}{\textcolor{black}{T8.3c}}{]}. For a conserved source, invariance under relabeling holds for every symmetric \(w\) and puts no further condition on \(w\) (a remark).

\runin
\emph{Signs of the differences} {[}\hyperlink{id.T8.5}{\textcolor{black}{T8.5}}{]}. For a bijective step \(T\) of a finite set and functions with values in a commutative ring, \(\sum_xf(x)\,(g(Tx)-g(x))=-\sum_x(f(x)-f(T^{-1}x))\,g(x)\): the forward difference \(\Delta^+\) is minus the adjoint of the backward difference \(\Delta^-\). Hence, on a finite orbit of commuting bijective marks, for \(F_{ij}=\Delta_i^+a_j-\Delta_j^+a_i\) and \(G_{ij}=-G_{ji}\): \(\tfrac12\sum_{i,j}\sum_xG_{ij}F_{ij}=\sum_j\sum_xJ_j\,a_j\) with \(J_j=-\sum_i\Delta_i^-G_{ij}\) (an immediate consequence), and \(\sum_j\Delta_j^-J_j=0\) by \hyperlink{st.6.6}{\textcolor{black}{Theorem~6.6}}, the backward differences being commuting additive maps. This source, with backward differences, and the source of \hyperlink{st.6.6}{\textcolor{black}{Theorem~6.6}} with forward differences are both conserved, each for its own differences; they are not equal site by site.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.9.2}{}}Theorem~9.2 (integer fields)} {[}\hyperlink{id.T8.4}{\textcolor{black}{T8.4}}, \hyperlink{id.T8.4b}{\textcolor{black}{T8.4b}}{]}. Real variations are not available among integer fields. (a)~For a subgroup \(\Theta\) of the fields, \(S(a)\le S(a+h)\) for all \(h\in\Theta\) exactly when \(2|q(a,h)-j(h)|\le q(h,h)\) for all \(h\in\Theta\). (b)~If \(h\) is in the radical and \(j(h)\ne0\), \(S\) has no minimum on any set closed under adding and subtracting \(h\). (c)~Let finitely many faces each carry a positive weight \(w_f\) and a real \(\lambda_f\); on integer strengths \(y\) the cost \(\sum_f(\tfrac12w_fy_f^2-\lambda_fy_f)\) has bounded sublevel sets, so its composition with any map from a nonempty set of fields to integer strengths has a minimum. The same holds for the cost \(\tfrac12\sum_{f,g}y_fw_{fg}y_g-\sum_f\lambda_fy_f\) of any response \(w\) on finitely many faces whose quadratic form is positive on every nonzero real \(y\): such a form is at least a positive multiple of \(\sum_fy_f^2\). The set of minimizing fields may be unbounded (it is unchanged by adding integer fields of zero strength). (d)~A minimum among integer fields need not satisfy the field equation (\(S(a)=a^2/2-a/3\) has its integer minimum at \(0\)) and need not be unique (\(n(n-1)\)). (e)~\emph{The criterion} {[}\hyperlink{id.T8.4c}{\textcolor{black}{T8.4c}}{]}: on finitely many edges and faces, for an additive strength map \(C\) of the integer fields, an additive source \(j\) and such a response \(w\), \(S(a)=\tfrac12w(Ca,Ca)-j(a)\) has a minimum among the integer fields exactly when \(j\) vanishes on every integer field of zero strength.

\runin
\emph{Proof of (e).} If \(j(h)\ne0\) with \(Ch=0\), compare \(a\) with \(a\pm h\). Conversely, extend \(C\) and \(j\) to rational fields. A rational field of zero strength is an integer field of zero strength divided by an integer, so \(j\) vanishes on the rational kernel of \(C\) and therefore is a function of the strength, \(j(a)=\sum_f\lambda_f(Ca)_f\); apply (c).\proofend

\Needspace{14\baselineskip}
\section*{10.\quad Realizations}
\addcontentsline{toc}{section}{10. Realizations}

Each realization names its additional inputs.

\subsection*{10.1\quad Phase}
\addcontentsline{toc}{subsection}{10.1 Phase}

\runin
\emph{Input:} an element \(z\) of a group.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.1}{}}Theorem~10.1 (exact loss)} {[}\hyperlink{id.T11.1}{\textcolor{black}{T11.1}}, \hyperlink{id.T13.1}{\textcolor{black}{T13.1}}{]}. Let \(A\) be an integer field and \(U_e=z^{A(e)}\). For parallel signed walks, \(W_U(p,q)=z^{F}\) with \(F=A(c(p)-c(q))\); two fields give the same comparison exactly when the order of \(z\) divides \(F-F'\) (for infinite order: \(F=F'\)); and the comparison is unchanged by relabeling.

So the phase recovers the strength of the chosen comparison modulo the order of \(z\), and exactly for infinite order. With \(z\) of infinite order, a family of comparisons that spans the cycles recovers the field modulo relabeling (an immediate consequence, with \hyperlink{st.5.1}{\textcolor{black}{Theorem~5.1}}). With \(z\) of order four on one loop, the fields \(1\) and \(5\) have the same phase data and differ by no relabeling (an immediate consequence).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.2}{}}Proposition~10.2} {[}\hyperlink{id.T11.2}{\textcolor{black}{T11.2}}, \hyperlink{id.T11.4}{\textcolor{black}{T11.4}}, \hyperlink{id.T13.5}{\textcolor{black}{T13.5}}, \hyperlink{id.T13.5c}{\textcolor{black}{T13.5c}}, \hyperlink{id.T13.5d}{\textcolor{black}{T13.5d}}{]}. (a)~Let \(G\) act on a set of internal values and let a signed walk lead from a root to every vertex. A section with \(\psi_y=U_e\psi_x\) on every edge with prescribed root value \(m\) exists exactly when \(m\) is fixed by the transports of all closed signed walks at the root; and a finite sum of positive weights times nonnegative sizes of the mismatches \(\psi_y-U_e\psi_x\) vanishes exactly when every mismatch vanishes, so zero energy is such a section. (b)~For \(U^*U=1\) in a star-ordered ring, \(2-U-U^*=(1-U)^*(1-U)\ge0\). (c)~For functions \(\psi\) on an abelian group of configurations \(a\) with values in a commutative ring, let \((T_c\psi)(a)=\psi(a-c)\) and \((M_f\psi)(a)=\chi(f(a))\psi(a)\) for an additive reading \(f\) and a multiplicative \(\chi\) with values in that ring; then \(M_fT_c=\chi(f(c))\,T_cM_f\), they commute when \(f(c)=0\), and for a finite subgroup \(H\) of translations the sum \(P=\sum_{c\in H}T_c\) satisfies \(P^2=|H|\,P\). (d)~On a cycle of \(N\) sites with a scalar \(u\ne0\) in a field, \((H_u\psi)_j=2\psi_j-u^{-1}\psi_{j+1}-u\psi_{j-1}\) has the modes \(\psi_j=\zeta^j\), \(\zeta^N=1\), with \(H_u\psi=(2-u^{-1}\zeta-u\zeta^{-1})\psi\); the eigenvalue is zero exactly when \(\zeta=u\), so if \(u^N\ne1\) no mode has eigenvalue zero {[}\hyperlink{id.T13.5d}{\textcolor{black}{T13.5d}}{]} (a total transport different from one excludes a zero mode, although a cycle has no face); for two different \(N\)-th roots of unity \(\sum_j\zeta^j\xi^{-j}=0\); if the \(N\) powers of \(\zeta\) are different, every \(\psi\) satisfies \(\sum_kc_k\zeta^{kj}=N\psi_j\) with \(c_k=\sum_m\psi_m\zeta^{-km}\) (the modes are complete where \(N\) is invertible). (e)~For real \(\kappa\) and \(a\ne0\): \(0\le\kappa^2-(2-2\cos\kappa a)/a^2\le a^2\kappa^4/12\) (when \(e^{i\kappa aN}=1\) this compares the eigenvalue of (d) for \(u=1\), \(\zeta=e^{i\kappa a}\), divided by \(a^2\), with the symbol \(\kappa^2\)).

\subsection*{10.2\quad Distances}
\addcontentsline{toc}{subsection}{10.2 Distances}

\runin
\emph{Inputs:} finitely many real readings \(h_i\) of the sites and weights \(w_i\ge0\). The field alone does not select them: on two sites with the zero field a constant reading gives distance \(0\) and the reading with values \(0,1\) gives distance \(1\) (in words). \hyperlink{st.10.9}{\textcolor{black}{Proposition~10.9}} gives one choice made from the field.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.3}{}}Theorem~10.3} {[}\hyperlink{id.T10.2}{\textcolor{black}{T10.2}}, \hyperlink{id.T10.3}{\textcolor{black}{T10.3}}{]}. \(d(x,y)=\big(\sum_iw_i(h_i(x)-h_i(y))^2\big)^{1/2}\) satisfies the triangle inequality. For finitely many points with coordinates \(Y\) (for the readings, \(Y_{xi}=\sqrt{w_i}\,h_i(x)\)) and a base point \(o\), \(B_{ij}=\tfrac12(d_{io}^2+d_{jo}^2-d_{ij}^2)\) is the Gram matrix of the differences from \(o\); it is positive semidefinite of rank at most the number of coordinates. Conversely a real positive semidefinite matrix of finite size is \(M=YY^{\mathsf T}\) for some coordinates \(Y\), and then \(M_{aa}+M_{bb}-2M_{ab}=\sum_k(Y_{ak}-Y_{bk})^2\); the least number of coordinates is the rank of \(M\): there are coordinates with exactly \(\operatorname{rank}M\) columns, and none with fewer. Applied to \(M=B\), whose row at \(o\) is zero, this recovers the distances, \(B_{aa}+B_{bb}-2B_{ab}=d_{ab}^2\), and gives the least number of coordinates of points with the given table (an immediate consequence).

A reading of integer \emph{fields} on a rooted graph is unchanged by every relabeling exactly when it depends on the field only through its readings on cycles {[}\hyperlink{id.T10.1}{\textcolor{black}{T10.1}}{]}. The least number of steps of a directed path satisfies the triangle inequality between vertices joined by directed paths, and it need not be symmetric (a directed ring of three edges: one step from \(a\) to \(b\), two from \(b\) to \(a\)) {[}\hyperlink{id.T10.2b}{\textcolor{black}{T10.2b}}{]}.

\runin
\emph{Common blocks} {[}\hyperlink{id.T10.6}{\textcolor{black}{T10.6}}{]}. For finitely many real readings \(h_b\) of finitely many sites (for a block \(b\) of sites, its indicator) with weights \(w_b\), put \(K_{xy}=\sum_bw_bh_b(x)h_b(y)\). The energy of a real source \(n\) is
\[E(n)=\tfrac12\sum_bw_b\Big(\sum_xn_xh_b(x)\Big)^2=\tfrac12\sum_{x,y}n_xK_{xy}n_y,\]
and \(2E(e_x-e_y)=\sum_bw_b(h_b(x)-h_b(y))^2\), the squared distance of \hyperlink{st.10.3}{\textcolor{black}{Theorem~10.3}} when \(w_b\ge0\). The cross term of two point sources of sizes \(q,q'\) at \(x\ne y\) is \(qq'K_{xy}\) (immediate). The distances do not determine the kernel: a further constant reading changes every \(K_{xy}\) and no distance (in words).

\subsection*{10.3\quad Ports and the cyclic reading}
\addcontentsline{toc}{subsection}{10.3 Ports and the cyclic reading}

\runin
\emph{Inputs:} a finite nonempty set of \emph{ports}: mutually exclusive local empty operations \(e_i\), with \(e_i^2=e_i\) and \(e_ie_j=0\) for \(i\ne j\). \emph{Condition P:} for every ordered pair of ports there is exactly one class \(u_{ij}\) of elementary transitions from port \(j\) to port \(i\), and a mismatch is the absorbing zero; this gives the \emph{composition table} \(u_{ij}u_{kl}=\delta_{jk}u_{il}\), \(u_{ii}=e_i\). For a transport, one transition for each ordered pair is the case of trivial loops (\hyperlink{st.8.2}{\textcolor{black}{Theorem~8.2}}(iv)). \emph{Condition A:} formal sums of transitions, with \(\sum_iu_{ii}=1\). The reading \(\tau\) uses complex coefficients, a further input.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.4}{}}Theorem~10.4} {[}\hyperlink{id.T9.1}{\textcolor{black}{T9.1}}, \hyperlink{id.T9.2}{\textcolor{black}{T9.2}}, \hyperlink{id.T9.3a}{\textcolor{black}{T9.3a}}, \hyperlink{id.T9.4}{\textcolor{black}{T9.4}}{]}. The matrix units (one entry \(1\), all others \(0\)) satisfy the composition table. In any ring, a family with this table and \(\sum_iu_{ii}=1\) is the image of the matrix units under a unique ring homomorphism from the integer matrices, \((x_{ij})\mapsto\sum x_{ij}u_{ij}\). In a commutative ring an element with square \(-1\) is the image of the Gaussian unit under a ring homomorphism. On the complex \(n\times n\) matrices, \(n\ge1\), a complex-linear reading with \(\tau(XY)=\tau(YX)\) and \(\tau(1)=1\) is \(\mathord{\operatorname{Tr}}/n\); it is positive and faithful, \(\tau(X^*X)=\sum|x_{ij}|^2/n\).

The image of the homomorphism is the subring generated by the family; complex coefficients are a further structure (in words: the matrix units of the complex \(2\times2\) matrices generate the integer matrices and do not produce \(i\)). Without cyclicity positivity can fail for \(n=2\) (\(2x_{11}-x_{22}\)). The homomorphism from the integer matrices is injective exactly when no nonzero integer vanishes in the ring {[}\hyperlink{id.T9.2b}{\textcolor{black}{T9.2b}}{]}: in characteristic zero the family generates a copy of the integer matrices, and otherwise a proper quotient.

\subsection*{10.4\quad Scale}
\addcontentsline{toc}{subsection}{10.4 Scale}

\runin
\emph{Inputs:} two conditions \(X,Y\) with actions \(A_s:X\to X\), \(A_t:Y\to Y\) and a comparison \(P:X\to Y\); for (d) also labels.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.5}{}}Definition~10.5.} A pair of natural numbers \((m,n)\) \emph{matches} if \(PA_s^m=A_t^nP\), that is, if the two routes agree for every starting point; equivalently, if every yes-or-no reading of \(Y\) agrees on the two routes {[}\hyperlink{id.T12.3a}{\textcolor{black}{T12.3a}}{]}.

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.6}{}}Theorem~10.6} {[}\hyperlink{id.T12.1}{\textcolor{black}{T12.1}}, \hyperlink{id.T12.2}{\textcolor{black}{T12.2}}, \hyperlink{id.T12.4}{\textcolor{black}{T12.4}}, \hyperlink{id.T12.5}{\textcolor{black}{T12.5}}, \hyperlink{id.T12.6}{\textcolor{black}{T12.6}}, \hyperlink{id.T13.1b}{\textcolor{black}{T13.1b}}{]}. (a)~\((0,0)\) matches and matching pairs add; matching composes along successive comparisons, and the converse fails (identity comparisons between integer translations by \(1,2,1\): the outer pair \((1,1)\) matches and no intermediate count exists). (b)~For invertible local actions (\(P\) need not be invertible) the matching pairs of signed counts form a subgroup \(E\subseteq\mathbb Z^2\); a subgroup \(E\ne0\) of \(\mathbb Z^2\) without nonzero elements \((n,0)\) and \((0,m)\) is \(\mathbb Z\,(m_0,n_0)\) for some \(m_0>0\), \(n_0\ne0\). (c)~If \(A_t\) is injective and \((m+m',n+n')\) and \((m',n')\) match, then \((m,n)\) matches; hence for every pair \((r,s)\) the multipliers \(k\) with \((kr,ks)\) matching are \(0\) only, or exactly the multiples of one \(d>0\). (d)~If \(X\) is nonempty and labels with values in an abelian group satisfy \(l_X\circ A_s=l_X+a\), \(l_Y\circ A_t=l_Y+b\), \(l_Y\circ P=l_X+c\), every matching pair has \(ma=nb\); for integer labels with positive increments every matching pair is a multiple of \((b/g,a/g)\), \(g=\gcd(a,b)\). (e)~In the translation model~--- both conditions the integers, translations by positive integers \(a\) and \(b\), \(P\) the identity~--- the matching pairs are exactly those multiples.

\runin
\emph{Proof.} (c) Apply the smaller match to \(A_s^mx\) and cancel \(A_t^{n'}\); the multipliers on a ray are then closed under addition and under differences, and division by the least positive one gives the claim. (d)~The two routes end at the same point; evaluate \(l_Y\) and cancel \(c\).\proofend

In (b), \(m_0\) is the smallest positive input count that occurs (immediate), and \(m_0,n_0\) need not be coprime. In (d) the labels are a condition, not a consequence, and the condition is not sufficient for a match: on \(\mathbb Z\times\{0,1\}\) let both actions raise the integer by one, let the second also exchange the two copies, and let \(P\) be the identity; the labels give \(m=n\), and only the pairs \((2k,2k)\) match (computed)~--- the labels see the position only, and the state above a position can differ. In (c) injectivity cannot be dropped: on \(\{0,1,2\}\) with \(T(0)=1\), \(T(1)=T(2)=2\), both actions equal to \(T\), and \(P\) the identity, the multipliers on the ray \((1,2)\) are \(0,2,3,4,\dots\) (computed). If \(a=qb+r\), the pairs with \(ma=nb\) correspond to the pairs with \(mr=(n-qm)b\) (one step of comparison by subtraction) {[}\hyperlink{id.T12.3b}{\textcolor{black}{T12.3b}}{]}. For labels with real increments and \(b\ne0\), a pair of integers, not both zero, with \(ma=nb\) exists exactly when \(a/b\) is rational; for an irrational ratio only \((0,0)\) can match {[}\hyperlink{id.T12.3b}{\textcolor{black}{T12.3b}}{]} (and the comparison by subtraction does not terminate; in words).

\subsection*{10.5\quad Two normalizations of a matrix}
\addcontentsline{toc}{subsection}{10.5 Two normalizations of a matrix}

\runin
\emph{Input:} a complex matrix \(Q\) with \(\operatorname{Tr}Q\ne0\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.7}{}}Proposition~10.7} {[}\hyperlink{id.T13.3b}{\textcolor{black}{T13.3b}}, \hyperlink{id.T13.6}{\textcolor{black}{T13.6}}, \hyperlink{id.T13.6b}{\textcolor{black}{T13.6b}}, \hyperlink{id.MT-IIIpp}{\textcolor{black}{MT-III″}}{]}. The \emph{trace normalization} \(\rho=Q/\mathord{\operatorname{Tr}}\,Q\) is \mbox{unchanged} when \(Q\) is multiplied by a nonzero scalar. If \(r\ne0\) and \(r^2=\operatorname{Tr}(Q^2)\) (the \emph{quadratic normalization} \(Q/r\)), then with \(s=r/\mathord{\operatorname{Tr}}\,Q\): \(Q/r=\rho/s\) and \(s^2=\operatorname{Tr}(\rho^2)\). For \(U^*U=1\), \(\operatorname{Tr}((UXU^*)^*(UXU^*))=\operatorname{Tr}(X^*X)\); also \(\operatorname{Tr}(UQU^*)=\operatorname{Tr}Q\) and \(\operatorname{Tr}((UQU^*)^2)=\operatorname{Tr}(Q^2)\), so both normalizations are carried by the change of frame (an immediate consequence of \(U^*U=1\) and \(\operatorname{Tr}(XY)=\operatorname{Tr}(YX)\)). For the cyclic normalized reading \(\tau=\mathord{\operatorname{Tr}}/n\) of \hyperlink{st.10.4}{\textcolor{black}{Theorem~10.4}}: \(\tau(UXU^*)=\tau(X)\), \(Q/\tau(Q)\) is unchanged by nonzero scalars, and \(\tau((UXU^*)^*(UXU^*))=\tau(X^*X)\). For shapes \(Q_x,Q_y\) at the two ends of a transport \(U\) and changes of frame \(H_x,H_y\) with \(H^*H=1\) {[}\hyperlink{id.T13.6b}{\textcolor{black}{T13.6b}}{]}: the mismatch \(Q_y-UQ_xU^*\) of the carried shape becomes \(H_y(Q_y-UQ_xU^*)H_y^*\), and its reading \(\operatorname{Tr}(X^*X)\) is unchanged.

A scalar phase of \(U\) does not enter \(UQ_xU^*\) (immediate), so this reading does not see it; a comparison of paths as in \hyperlink{st.10.1}{\textcolor{black}{Theorem~10.1}} does. The two normalizations by the trace differ by the factor \(n\): \(Q/\tau(Q)=n\rho\). Positivity of \(Q\) is not assumed and is not implied; for a \(Q\) that is not self-adjoint \(\operatorname{Tr}(Q^2)\) and \(\operatorname{Tr}(Q^*Q)\) differ (in the manuscript \(Q\) is positive, and they agree).

\subsection*{10.6\quad Descent, and the third main theorem}
\addcontentsline{toc}{subsection}{10.6 Descent, and the third main theorem}

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.8}{}}Proposition~10.8 (descent)} {[}\hyperlink{id.T13.2}{\textcolor{black}{T13.2}}{]}. For an onto reading \(P\) and an evolution \(U\) there is exactly one \(V\) with \(PU=VP\) exactly when \(Px=Py\) implies \(PUx=PUy\); then \(PU^k=V^kP\). Two onto readings of the same histories correspond by a bijection exactly when they have the same fibres.

\runin
\emph{Proof.} \(V(Px)=P(Ux)\) is well defined by the condition and unique because \(P\) is onto; induction gives the iterate.\proofend

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.III}{}}Main~theorem~III} {[}\hyperlink{id.MT-III}{\textcolor{black}{MT-III}}, \hyperlink{id.MT-IIIp}{\textcolor{black}{MT-III′}}, \hyperlink{id.MT-IIIpp}{\textcolor{black}{MT-III″}}{]}. Three statements hold.

\begin{enumerate}
\renewcommand{\labelenumi}{(\arabic{enumi})}
\tightlist
\item
  \emph{Phase.} On a rooted graph with two parallel signed walks and integer fields: the additive strength is unchanged by relabeling; the phase comparison is \(z^F\); two fields give the same phase comparison exactly when the order of \(z\) divides the difference of their strengths (for infinite order: equal strengths); and a reading of integer fields is unchanged by relabeling exactly when it depends only on the readings on cycles.
\item
  \emph{Scale.} A pair matches exactly when every yes-or-no reading agrees on the two routes; for labels as in \hyperlink{st.10.6}{\textcolor{black}{Theorem~10.6}}(d) and a point of \(X\), a matching pair has \(ma=nb\); matching composes.
\item
  \emph{Matrix readings.} For a finite nonempty set of \(n\) ports: a complex-linear cyclic normalized reading \(\tau\) of their matrices is \(\mathord{\operatorname{Tr}}/n\); \(\tau(UXU^*)=\tau(X)\) for \(U^*U=1\); for a matrix \(Q\) with \(\tau(Q)\ne0\), \(Q/\tau(Q)\) is unchanged by nonzero scalars; \(\tau((UXU^*)^*(UXU^*))=\tau(X^*X)\).
\end{enumerate}

These are three statements over different data. Only (1) takes the field as an input, together with \(z\).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.9}{}}Proposition~10.9 (two outputs of one field)} {[}\hyperlink{id.T13.8}{\textcolor{black}{T13.8}}{]}. Let \(A\) be an integer edge field on \(\mathbb Z^d\), \(d\) finite (a field on a marked orbit, pulled back), with face values \(F_{ij}=D_iA_j-D_jA_i\) based at each site. Take the \(F_{ij}(x)\) as the readings of the site \(x\), with the squared distance \(\sum_{i,j}(F_{ij}(x)-F_{ij}(y))^2\) (it can vanish for different sites), and for an element \(z\) of a group the transport \(z^{A}\). Then the transport around the elementary square of the marks \(i,j\) based at \(x\) is \(z^{-F_{ij}(x)}\) (the sign is that of the order of \hyperlink{st.8.5}{\textcolor{black}{Theorem~8.5}}); two fields with the same face values have the same distances and the same phases of all elementary squares; a relabeling changes neither.

So the distance of Section~10.2 with the face values as readings and the phases of the elementary squares are constructed from one field and depend on it only through its strength. (Around a return of the orbit the phase need not be determined by the face values: on a ring of three sites the constant fields \(0\) and \(1\) have the same face values and the phases \(1\) and \(z^3\), which differ when \(z^3\ne1\); in words.) Matched counts also arise from a field at one site (in words): for two executable loops \(p,q\) at a site with positive integer readings \(a,b\), the repetitions \(p^m\) and \(q^n\) reach the same recorded site (\hyperlink{st.4.6}{\textcolor{black}{Theorem~4.6}}) exactly when \(ma=nb\), that is, by \hyperlink{st.10.6}{\textcolor{black}{Theorem~10.6}}(e), for the multiples of \((b/g,a/g)\). Matched counts between two different conditions and the matrix readings of Section~10.3 need the further inputs named there; a construction of them from the same field is not proved here. Of the three outputs of~\cite[F10.1]{ref6} the evolution is treated here only on a cycle (\hyperlink{st.10.2}{\textcolor{black}{Proposition~10.2}}(d)) and for configurations (\hyperlink{st.10.2}{\textcolor{black}{Proposition~10.2}}(c)).

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.10.10}{}}Example~10.10 (the square)} {[}\hyperlink{id.T13.4}{\textcolor{black}{T13.4}}{]}. Sites \(0,1,2,3\), routes \(0\to1\to3\) and \(0\to2\to3\), the field with value \(k\) on the edge \(0\to1\) and \(0\) on the others. The strength of the comparison of the two routes is \(k\). With \(z\) of order four the comparison of the phases is \(z^k\): it is the same for \(k=1\) and \(k=5\) and different for \(k=0\). With the numbers of the two kinds of step as site readings (an input), the distances are those of the points \((0,0),(1,0),(0,1),(1,1)\), of rank two, for every \(k\) (in words). With the site \(0\) as base point the Gram matrix of \hyperlink{st.10.3}{\textcolor{black}{Theorem~10.3}} is
\[\begin{pmatrix}1&0&1\\0&1&1\\1&1&2\end{pmatrix}.\]
With \(z=i\) and, as further inputs, equal splitting and the two outputs \((p_1\pm p_2)/2\) of the phases \(p_1,p_2\) of the two routes, the weights of the outputs are \((\tfrac12,\tfrac12)\) for \(k=1\) and for \(k=5\) and \((1,0)\) for \(k=0\); among the fields with values modulo four there are four classes modulo relabeling (computed). So these distances do not determine the field, and one phase does not determine the integer strength.

\section*{11.\quad The two principles in the system}
\addcontentsline{toc}{section}{11. The two principles in the system}

The statements above do not use the two principles as premises. Instances occur as follows.

\runin
\emph{Principle 1.} At a site, two different effective actions that agree there (\hyperlink{st.2.6}{\textcolor{black}{Proposition~2.6}}); for recorded actions, after the record is forgotten (\hyperlink{st.4.7}{\textcolor{black}{Proposition~4.7}}(c)).

\runin
\emph{Principle 2.} Here \(X\) is an element of an algebra of additive maps (a map of sites is read as the additive map it induces on the free abelian group on the sites), \(\mathcal L,\mathcal R\) are additive maps of that algebra and \(K\) is specified independently of \(X\). Instances: the operator of \hyperlink{st.6.6}{\textcolor{black}{Theorem~6.6}}, when the two composites vanish, has square zero (\(\mathcal L=0\), \(\mathcal R=\mathrm{id}\), \(K=0\)); so has the operator \(d\) of \hyperlink{st.7.3}{\textcolor{black}{Theorem~7.3}} on the sum of all degrees; the coefficient unit, \(J^2=-1\); idempotents, \(X^2=X\); on the orbit \(b_n=X^nb\) of a vector under a linear map, \(b_{n+2}=ub_{n+1}+vb_n\) for all \(n\) exactly when \((X^2-uX-v\,\mathrm{id})\,b_n=0\) for all \(n\) {[}\hyperlink{id.T1.9}{\textcolor{black}{T1.9}}{]}, that is, when the restriction of \(X\) to the span of the orbit, which \(X\) maps into itself, satisfies \(X^2-uX=v\,\mathrm{id}\). With one real unknown, \(X^2=uX+v\) has a solution exactly when \(u^2+4v\ge0\) {[}\hyperlink{id.T14.4}{\textcolor{black}{T14.4}}{]}. Beside these instances: for covariant differences (\hyperlink{st.8.5}{\textcolor{black}{Theorem~8.5}}), \(S_iS_j=W_{ij}S_jS_i\) holds for every ordered field and is an identity; it constrains the transport when a condition on the face reading is imposed independently of the transport. (On pairs of sections, with \(X\) exchanging the two components by \(S_i\) and \(S_j\), \(X^2\) is diagonal with entries \(S_iS_j\), \(S_jS_i\), and the relation is \(\mathcal R(X^2)=0\) for \(\mathcal R(M)=M_{11}-W_{ij}M_{22}\); in words.)

The two principles force no nonzero field: in the reset model (one action, the outcome says whether any action was carried out) both have instances and, with only the zero reading admitted, every strength is zero {[}\hyperlink{id.T0.6}{\textcolor{black}{T0.6}}{]}; in the same model the field with value \(1\) on the loop has strength \(F(a,aa)=-1\) (in words): the principles neither force nor exclude a field. Two specified instances~--- ``two different effective actions agree at a site'' and ``the designated action satisfies \(X^2=X\)''~--- are independent: four finite models realize the four combinations {[}\hyperlink{id.T14.3}{\textcolor{black}{T14.3}}{]} (one site with the identity; two sites with the exchange; two sites with the reset; exchange and reset with the exchange designated).

\section*{12.\quad Conditions and models}
\addcontentsline{toc}{section}{12. Conditions and models}

For each condition in the table, a model shows that the stated implication fails when the condition is dropped and the other data are kept (the row of \hyperlink{st.6.2}{\textcolor{black}{Theorem~6.2}} drops two conditions together). Models for further conditions stand in the text: finitely many edges in \hyperlink{st.6.5}{\textcolor{black}{Theorem~6.5}}(b), two marks in \hyperlink{st.7.5}{\textcolor{black}{Theorem~7.5}}(b), the return paths in \hyperlink{st.12.1}{\textcolor{black}{Theorem~12.1}}. Three more (in words): without semidefiniteness in \hyperlink{st.9.1}{\textcolor{black}{Theorem~9.1}}(b), \(q(a,a)=-a^2\), \(j=0\) has the solution \(0\), a maximum; without faithfulness in \hyperlink{st.8.5}{\textcolor{black}{Theorem~8.5}}, under the trivial action every commutator vanishes for arbitrary \(W_{ij}\); without invertible local actions in \hyperlink{st.10.6}{\textcolor{black}{Theorem~10.6}}(b), in the three-state model \((2,4)\) and \((3,6)\) match and \((1,2)\) does not.

\Needspace{8\baselineskip}
{\small\setlength{\tabcolsep}{6.0pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{188.9pt}>{\raggedright\arraybackslash}p{109.1pt}>{\raggedright\arraybackslash}p{145.9pt}@{}}
\caption{Conditions, and the models that show what fails without them.}\\
\toprule
\textbf{\boldmath Implication tested} & \textbf{\boldmath Condition dropped} & \textbf{\boldmath Model} \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l@{}}{\small\textbf{Table~\thetable} (continued)}\\\addlinespace[3pt]
\toprule
\textbf{\boldmath Implication tested} & \textbf{\boldmath Condition dropped} & \textbf{\boldmath Model} \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
a reading with \(h(\epsilon)=0\) is a path sum (\hyperlink{st.4.1}{\textcolor{black}{Theorem~4.1}}) & increments depend only on site and step & \(h(a^n)=n^2\) on one site (computed) \\\addlinespace[3pt]
zero strength on valid pairs gives removability on the graph considered (\hyperlink{st.4.3}{\textcolor{black}{Theorem~4.3}}) & the graph is \(\Gamma\) & on \(\bar\Gamma\): \hyperlink{st.4.8}{\textcolor{black}{Example~4.8}} \\\addlinespace[3pt]
flat implies removable (\hyperlink{st.4.3}{\textcolor{black}{Theorem~4.3}} with all comparisons) & all comparisons are selected & the ring of three edges with none selected \\\addlinespace[3pt]
comparisons from a root span the cycles (\hyperlink{st.5.2}{\textcolor{black}{Theorem~5.2}}) & directed paths from a root to every vertex & two sources and two sinks (computed) \\\addlinespace[3pt]
relations and single divisibilities decide a potential (\hyperlink{st.6.2}{\textcolor{black}{Theorem~6.2}}) & finitely many comparisons and edges & \hyperlink{st.6.3}{\textcolor{black}{Theorem~6.3}} \\\addlinespace[3pt]
flat fields detect every unsourced current (\hyperlink{st.6.5}{\textcolor{black}{Theorem~6.5}}(a)) & values that separate the classes of \(C_1/R\) & integer fields on the loop compared twice \\\addlinespace[3pt]
the orbit is the abelian displacements modulo returns (\hyperlink{st.7.1}{\textcolor{black}{Theorem~7.1}}) & the marks commute as actions & \(T_1=(0\,1\,2\,3)\), \(T_2=(2\,3)\), \(x_0=2\), \(\pi(m)=T_1^{m_1}T_2^{m_2}x_0\): \(\pi(1,0)=\pi(0,1)=3\) and \(\pi(1,-1)=0\ne x_0\) (computed) \\\addlinespace[3pt]
a flat field is the difference of a label (\hyperlink{st.7.5}{\textcolor{black}{Theorem~7.5}}(a)) & no nonzero displacement fixes a point & a ring of \(N\) edges with a constant field \(b\), \(Nb\ne0\) \\\addlinespace[3pt]
trivial loops give a frame (\hyperlink{st.8.2}{\textcolor{black}{Theorem~8.2}}) & closed \emph{signed} walks & the directed diamond \\\addlinespace[3pt]
conjugate transports at the root give a change of frame (\hyperlink{st.8.3}{\textcolor{black}{Theorem~8.3}}) & walks from the root to every vertex & a loop aside from the root \\\addlinespace[3pt]
a minimum satisfies the field equation (\hyperlink{st.9.1}{\textcolor{black}{Theorem~9.1}}(b)) & real variations & source \(1/3\) among integer fields \\\addlinespace[3pt]
agreement up to length \(k\) is equivalence (\hyperlink{st.2.7}{\textcolor{black}{Proposition~2.7}}) & stability at \(k\) & the outcome ``at least two actions'' \\\addlinespace[3pt]
the multipliers on a ray are \(0\) only or the multiples of one number (\hyperlink{st.10.6}{\textcolor{black}{Theorem~10.6}}(c)) & injectivity of the second action & three states (computed) \\\addlinespace[3pt]
a normalized linear reading is positive (\hyperlink{st.10.4}{\textcolor{black}{Theorem~10.4}}) & cyclicity & \(2x_{11}-x_{22}\) \\*\addlinespace[3pt]
readings along executable histories fill the coset (\hyperlink{st.12.1}{\textcolor{black}{Theorem~12.1}}) & closed protocols can undo their reading & one loop with the integer value \(1\) (in words) \\
\end{longtable}}

\statement
\textbf{\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{st.12.1}{}}Theorem~12.1 (readings along executable histories)} {[}\hyperlink{id.T2.3c}{\textcolor{black}{T2.3c}}{]}. On a graph with a root and chains \(p_x\) as in \hyperlink{st.5.1}{\textcolor{black}{Theorem~5.1}}, the readings of a field on the signed chains from the root to \(x\) (chains \(c\) with \(\partial_1c=[x]-[o]\)) are the coset \(A(p_x)+A(Z)\). Let every vertex be reached from the root and the root from every vertex by directed paths. Then, for every \(x\), every reading of a signed chain from the root to \(x\) is the reading of a directed path from the root to \(x\), exactly when for every directed closed path at the root some directed closed path at the root has the opposite reading. This holds whenever \(B\) is finite.

\runin
\emph{Proof.} Let \(M\) be the readings of directed closed paths at the root, \(H=A(Z)\), and \(P_x\) the readings of directed paths from the root to \(x\). For an attainable \(b\in P_x\): \(b+M\subseteq P_x\subseteq b+H\). Taking \(x\) the root, fullness gives \(M=H\), a group. Conversely, by \hyperlink{st.5.2}{\textcolor{black}{Theorem~5.2}} and a common return path the differences of elements of \(M\) generate \(H\); if \(M\) is closed under negation it is a subgroup, so \(M=H\) and the fibres are full.\proofend

Two loops with readings \(+1\) and \(-1\) have full fibres although the values have infinite order; two parallel edges to a vertex without return, with readings \(0,1\) modulo \(5\), do not (computed).

No separating model is recorded for finite dimension in \hyperlink{st.9.1}{\textcolor{black}{Theorem~9.1}}(e) beyond a model in words, on a smaller space than all edge fields (finitely supported real sequences with the dot product and \(j(x)=\sum x_i\): the radical is zero and no sequence represents \(j\)).

\section*{13.\quad An open question}
\addcontentsline{toc}{section}{13. An open question}

A rule by which one field \emph{determines} matched counts between two different conditions, and ports with their matrix readings, as it determines the distances and phases of \hyperlink{st.10.9}{\textcolor{black}{Proposition~10.9}}. (Constructions that place such data beside the field exist and are not meant.)

Interfaces with smooth realizations (field equations on a chart, the variation of a quadratic functional of an ordered field, a metric with its connection, a Hilbert space with its evolution) need inputs that the theory does not contain and are not results of this paper.

\section*{14.\quad Formal verification}
\addcontentsline{toc}{section}{14. Formal verification}

The statements with an identifier in brackets are proved in Lean 4 (version 4.37.0-rc1) with Mathlib~\cite{ref7,ref8}, using only the three standard axioms (propositional extensionality, choice, quotient soundness). Not formal statements, and marked in the text: models ``computed'' (recomputed by independent programs with exact arithmetic) or ``in words''; readings of a formal statement on a graph (\hyperlink{st.6.3}{\textcolor{black}{Theorem~6.3}}); and immediate consequences that the text draws from a cited statement (``hence'', ``so'', ``consequently'', ``an immediate consequence''). The proofs in the text are summaries of the formal proofs. Statements proved on the total quotient \(\bar\Gamma\) only are marked (\hyperlink{st.4.7}{\textcolor{black}{Proposition~4.7}}(a)); \hyperlink{st.I}{\textcolor{black}{Main~theorem~I}} on \(\Gamma\) is proved on the valid graph itself; the statements of Section~4 are proved for valid protocols and admissible steps, with the field given on \(\bar\Gamma\) and used only on admissible steps. The existence of the diagonal form in \hyperlink{st.6.2}{\textcolor{black}{Theorem~6.2}} is a hypothesis of the formal statement. The appendix maps identifiers to formal declarations.

\section*{15.\quad Relation to the earlier papers}
\addcontentsline{toc}{section}{15. Relation to the earlier papers}

Papers~I--IV and \emph{Abstract Physics Topics~I}~\cite{ref1,ref2,ref3,ref4,ref5} are not changed. Four of their formal statements are derived in the formal library of this paper (the first from a formal statement {[}\hyperlink{id.T1.8}{\textcolor{black}{T1.8}}{]} on readings unchanged by a family of maps, which is not stated above) and checked against the published formal libraries, each being one formal component of the statement named: invariance of a reading under a family of maps as factorization through the generated equivalence (Topics~I, ATG.11.T01); \hyperlink{st.10.8}{\textcolor{black}{Proposition~10.8}}, second statement (I.21.T01, IV.08.T02); \hyperlink{st.10.8}{\textcolor{black}{Proposition~10.8}}, first statement (I.06.T05, I.16.T01, IV.02.T02); the iterate \(PU^k=V^kP\) of \hyperlink{st.10.8}{\textcolor{black}{Proposition~10.8}}, in the published form with two readings related by the map (I.18.T01). \hyperlink{st.10.6}{\textcolor{black}{Theorem~10.6}}(b) is the formal statement of SA3.08 and SA3.10 of the author's manuscript on scale arithmetic~\cite{ref6}, where uniqueness and the ratio are also given.

\section*{16.\quad Relation to existing work}
\addcontentsline{toc}{section}{16. Relation to existing work}

\runin
\textbf{Origin of the framework and scope of the comparison.} The theory of which this paper is a part originated in a question concerning abstract algebra: which physical forms correspond to given algebraic structures. The investigation proceeded from algebraic relations, in which neither space, time nor a particular physical quantity is presupposed, to their candidate physical realizations, and not from the existing physical theories towards a common abstraction. The two principles were formulated in the course of this investigation, and the theory was subsequently developed by means of them, by derivation, with the choices and inputs named at each statement. The present paper starts before operands are identified, and its statements do not use the two principles as premises (Section~11). The comparison with the literature given here was undertaken after the present paper had been set out as a whole; it concerns the system, and the sources of known results are named in the last paragraph of this section.

\runin
\textbf{The system as a whole.} The system starts from one test on histories of actions. Equality of outcomes under every continuation gives the sites; on the graph of sites, fields, strengths, sources and orbits are described through selected comparisons of histories, and every further datum is a named input. The theories of related subject treat parts of this range. The theory of automata, and for stochastic processes that of causal states (Shalizi and Crutchfield~\cite{ref9}), obtains states from histories and places no field on them. The theory of voltage and gain graphs (Gross~\cite{ref10}, Zaslavsky~\cite{ref11}) and the theory of maps along closed walks (Gershuni~\cite{ref12}) place values on a graph that is given in advance. Lattice gauge theory (Wilson~\cite{ref13}) places a gauge field on a lattice of spacetime that is given in advance. The quantification of causally ordered events (Knuth and Bahreyni~\cite{ref14}) and the rewriting models (Wolfram~\cite{ref15}) obtain structures of spacetime from ordered events or from histories of rewriting; they do not start from the equality of outcomes under every continuation. In the searches undertaken up to 3 January 2027 no earlier system was found that obtains the sites from such a test and describes fields, sources, orbits and their realizations on them. The novelty claimed is that of the system as a whole; it is a new whole and not a combination of known results, and single components have precedents. A search cannot exclude that an earlier formulation exists.

\runin
\textbf{Known results in the system.} Known theorems are to be expected among the statements of such a system, since it uses the mathematics of automata, graphs and lattices. Beside those named in the text, the following are known; no priority is claimed for them: the theorem of Myhill and Nerode (\hyperlink{st.2.5}{\textcolor{black}{Proposition~2.5}}), with its form for functions computed by transducers (\hyperlink{st.4.1}{\textcolor{black}{Theorem~4.1}}; Gerdjikov and Mihov~\cite{ref16}); potentials and switching of gain graphs (Theorems~\hyperlink{st.4.3}{\textcolor{black}{4.3}}, \hyperlink{st.4.4}{\textcolor{black}{4.4}}, \hyperlink{st.5.1}{\textcolor{black}{5.1}}, \hyperlink{st.5.2}{\textcolor{black}{5.2}} and \hyperlink{st.8.1}{\textcolor{black}{8.1}} to \hyperlink{st.8.3}{\textcolor{black}{8.3}}; \cite{ref11,ref12}); the cohomology of a graph with attached faces (\hyperlink{st.I}{\textcolor{black}{Main~theorem~I}}) and homomorphisms of its fundamental group modulo conjugation (\hyperlink{st.8.6}{\textcolor{black}{Theorem~8.6}}); the Smith normal form (\hyperlink{st.6.2}{\textcolor{black}{Theorem~6.2}}); the complex of commuting differences (Theorems~\hyperlink{st.7.3}{\textcolor{black}{7.3}} to \hyperlink{st.7.7}{\textcolor{black}{7.7}}); the attainment of the minimum of a polynomial with rational coefficients on integer points (\hyperlink{st.9.2}{\textcolor{black}{Theorem~9.2}}(e) for rational data; Del Pia and Sommerfeld~\cite{ref17}); the criterion for the strong connection of a derived digraph (close to \hyperlink{st.12.1}{\textcolor{black}{Theorem~12.1}}; Lei, Müller and Vallières~\cite{ref18}); and exact lumpability (\hyperlink{st.10.8}{\textcolor{black}{Proposition~10.8}}).

\section*{Statement on the use of AI}
\addcontentsline{toc}{section}{Statement on the use of AI}

The ideas, the framework and the principal derivations of this work are the author's. The formal text, the formal proofs in Lean 4 and the computational checks were prepared with the assistance of AI systems (Claude, Anthropic; ChatGPT, OpenAI) under the author's direction. Independent reviews by such systems were used. They found errors of statement in earlier drafts, and they supplied: \hyperlink{st.4.8}{\textcolor{black}{Example~4.8}}; the example of \hyperlink{st.6.3}{\textcolor{black}{Theorem~6.3}}; the exact condition of \hyperlink{st.12.1}{\textcolor{black}{Theorem~12.1}}; the models with two copies and with three states after \hyperlink{st.10.6}{\textcolor{black}{Theorem~10.6}}; the formulation of \hyperlink{st.I}{\textcolor{black}{Main~theorem~I}} as one statement; and Theorems~\hyperlink{st.4.5}{\textcolor{black}{4.5}}, \hyperlink{st.7.8}{\textcolor{black}{7.8}} and the last statement of \hyperlink{st.8.5}{\textcolor{black}{Theorem~8.5}} as proposals. Every finding, example and proposal was verified before it was used.

\addtocontents{toc}{\protect\contentsgap}
\Needspace{13\baselineskip}
\section*{Appendix: map of formal statements}
\addcontentsline{toc}{section}{Appendix: map of formal statements}

For each identifier cited in the text, in the order of the identifiers, the declarations of the Lean library that prove it.

{\small\setlength{\tabcolsep}{6.0pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{57.5pt}>{\raggedright\arraybackslash}p{398.5pt}@{}}
\caption{Statements and the formal declarations that prove them.}\\
\toprule
\textbf{\boldmath Statement} & \textbf{\boldmath Formal declarations} \\
\midrule
\endfirsthead
\multicolumn{2}{@{}l@{}}{\small\textbf{Table~\thetable} (continued)}\\\addlinespace[3pt]
\toprule
\textbf{\boldmath Statement} & \textbf{\boldmath Formal declarations} \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T0.1}{}}T0.1 & \texttt{Test.\allowbreak{}futEq\_equivalence}, \texttt{Test.\allowbreak{}FutEq.\allowbreak{}append\_right}, \texttt{Test.\allowbreak{}act}, \texttt{Test.\allowbreak{}act\_cls}, \texttt{Test.\allowbreak{}actEq\_equivalence}, \texttt{Test.\allowbreak{}ActEq.\allowbreak{}append}, \texttt{Test.\allowbreak{}act\_append}, \texttt{Test.\allowbreak{}act\_nil}, \texttt{Test.\allowbreak{}act\_eq\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T0.2}{}}T0.2 & \texttt{Test.\allowbreak{}FutEq.\allowbreak{}valid\_iff}, \texttt{Test.\allowbreak{}ClassValid}, \texttt{Test.\allowbreak{}Valid.\allowbreak{}of\_append}, \texttt{Test.\allowbreak{}Site}, \texttt{Test.\allowbreak{}start}, \texttt{Test.\allowbreak{}site\_reached}, \texttt{Test.\allowbreak{}actEq\_iff\_on\_valid}, \texttt{Test.\allowbreak{}futEq\_of\_not\_valid}, \texttt{Test.\allowbreak{}out\_append\_of\_not\_valid} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T0.3}{}}T0.3 & \texttt{Realization.\allowbreak{}futEq\_of\_run\_eq}, \texttt{Realization.\allowbreak{}cls\_well\_defined}, \texttt{Realization.\allowbreak{}toClass}, \texttt{Realization.\allowbreak{}toClass\_run}, \texttt{Realization.\allowbreak{}toClass\_surjective}, \texttt{Realization.\allowbreak{}toClass\_unique} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T0.4}{}}T0.4 & \texttt{Test.\allowbreak{}PrincipleOneAt}, \texttt{Test.\allowbreak{}not\_principleOneAt\_of\_actEq}, \texttt{Test.\allowbreak{}futEq\_iff\_substitution} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T0.6}{}}T0.6 & \texttt{resetTest}, \texttt{reset\_one\_eq\_two}, \texttt{reset\_nil\_ne\_step}, \texttt{reset\_principleOne}, \texttt{reset\_no\_principleOne\_at\_start}, \texttt{twoEdge\_strength}, \texttt{twoEdge\_not\_label} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.1a}{}}T1.1a & \texttt{batch}, \texttt{length\_succession}, \texttt{length\_batch}, \texttt{batch\_comm} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.2a}{}}T1.2a & \texttt{Test.\allowbreak{}actEq\_rep\_mul} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.3}{}}T1.3 & \texttt{Test.\allowbreak{}count\_classification}, \texttt{Test.\allowbreak{}actEq\_rep\_reduce}, \texttt{Test.\allowbreak{}cancellation\_fails}, \texttt{Test.\allowbreak{}exists\_index\_period}, \texttt{Test.\allowbreak{}count\_trichotomy} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.3b}{}}T1.3b & \texttt{Test.\allowbreak{}cancellation\_fails} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.4}{}}T1.4 & \texttt{Test.\allowbreak{}actEq\_of\_perm\_iff\_commute} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.5}{}}T1.5 & \texttt{SignedRecords.\allowbreak{}of\_eq\_of\_iff}, \texttt{SignedRecords.\allowbreak{}of\_injective\_iff\_cancel}, \texttt{SignedRecords.\allowbreak{}reading\_eq\_of\_add\_eq} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.6}{}}T1.6 & \texttt{SignedRecords.\allowbreak{}of\_eq\_zero\_of\_idempotent}, \texttt{SignedRecords.\allowbreak{}reading\_idempotent}, \texttt{period\_of\_reading}, \texttt{reading\_of\_period}, \texttt{reading\_of\_count}, \texttt{reading\_of\_count\_kinds} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.7}{}}T1.7 & \texttt{Supplements.\allowbreak{}same\_image\_iff\_sub\_mem\_ker}, \texttt{Supplements.\allowbreak{}zero\_class\_eq\_ker} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.8}{}}T1.8 & \texttt{Invariants.\allowbreak{}conserved\_iff\_eqvGen}, \texttt{Invariants.\allowbreak{}changes}, \texttt{Invariants.\allowbreak{}invariant\_iff\_changes\_le\_ker}, \texttt{Invariants.\allowbreak{}invariant\_lift}, \texttt{Invariants.\allowbreak{}quotient\_invariant} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T1.9}{}}T1.9 & \texttt{Invariants.\allowbreak{}recurrence\_iff\_quadratic} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.1}{}}T2.1 & \texttt{Test.\allowbreak{}detection}, \texttt{Test.\allowbreak{}incrementField}, \texttt{Test.\allowbreak{}field\_unique} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.3}{}}T2.3 & \texttt{Test.\allowbreak{}recorded}, \texttt{Test.\allowbreak{}recorded\_futEq\_iff}, \texttt{Test.\allowbreak{}futEq\_of\_recorded}, \texttt{Test.\allowbreak{}recorded\_futEq\_eq\_base\_iff}, \texttt{Test.\allowbreak{}recorded\_futEq\_relabel}, \texttt{Graph.\allowbreak{}reading\_fibre}, \texttt{Graph.\allowbreak{}directed\_fibre\_iff}, \texttt{Graph.\allowbreak{}directed\_fibre}, \texttt{Graph.\allowbreak{}loopReadings}, \texttt{Graph.\allowbreak{}pathReading\_append}, \texttt{Test.\allowbreak{}recorded\_refines\_comp\_hom}, \texttt{Test.\allowbreak{}recorded\_universal}, \texttt{Test.\allowbreak{}recorded\_out\_comp\_hom}, \texttt{Test.\allowbreak{}strength\_comp\_hom}, \texttt{Test.\allowbreak{}record\_refines\_iff}, \texttt{no\_hom\_two\_to\_one} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.3c}{}}T2.3c & \texttt{Graph.\allowbreak{}reading\_fibre}, \texttt{Graph.\allowbreak{}directed\_fibre\_iff}, \texttt{Graph.\allowbreak{}directed\_fibre}, \texttt{Graph.\allowbreak{}loopReadings}, \texttt{Graph.\allowbreak{}pathReading\_append} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.3d}{}}T2.3d & \texttt{Test.\allowbreak{}recorded\_refines\_comp\_hom}, \texttt{Test.\allowbreak{}recorded\_universal}, \texttt{Test.\allowbreak{}recorded\_out\_comp\_hom}, \texttt{Test.\allowbreak{}strength\_comp\_hom} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.3e}{}}T2.3e & \texttt{Test.\allowbreak{}record\_refines\_iff}, \texttt{no\_hom\_two\_to\_one} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.4}{}}T2.4 & \texttt{Test.\allowbreak{}strength\_eq\_zero\_of\_reading\_in\_test}, \texttt{Test.\allowbreak{}principleOne\_on\_paths} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.6}{}}T2.6 & \texttt{Test.\allowbreak{}field\_of\_comparisons}, \texttt{Test.\allowbreak{}valid\_field\_of\_comparisons} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.7}{}}T2.7 & \texttt{Test.\allowbreak{}valid\_detection}, \texttt{Test.\allowbreak{}valid\_strength\_zero\_iff}, \texttt{Test.\allowbreak{}valid\_field\_unique}, \texttt{Test.\allowbreak{}valid\_cycle\_mem\_span}, \texttt{Test.\allowbreak{}valid\_strength\_zero\_iff\_cycles}, \texttt{Test.\allowbreak{}valid\_same\_strength\_iff}, \texttt{Test.\allowbreak{}pathReading\_of\_valid\_label}, \texttt{failField\_valid\_flat}, \texttt{failField\_total\_not\_flat} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T2.X3}{}}T2.X3 & \texttt{gridTest}, \texttt{grid\_actEq}, \texttt{grid\_futEq}, \texttt{grid\_strength}, \texttt{grid\_principleOne\_on\_paths}, \texttt{grid\_not\_label} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.3}{}}T3.3 & \texttt{Graph.\allowbreak{}eval\_all\_zero\_iff}, \texttt{Graph.\allowbreak{}eval\_indicator}, \texttt{Graph.\allowbreak{}eval\_all\_zmod\_zero\_iff}, \texttt{Graph.\allowbreak{}eval\_zmod\_indicator} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.4}{}}T3.4 & \texttt{Graph.\allowbreak{}bd1\_mapDomain}, \texttt{Graph.\allowbreak{}eval\_mapDomain}, \texttt{Graph.\allowbreak{}mapDomain\_cycle}, \texttt{Graph.\allowbreak{}mapDomain\_comp\_symm}, \texttt{Graph.\allowbreak{}d0\_comp\_symm}, \texttt{Graph.\allowbreak{}d1\_comp\_symm} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.5}{}}T3.5 & \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}same\_on\_cycles\_iff}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}extend} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.6b}{}}T3.6b & \texttt{Graph.\allowbreak{}cycle\_mem\_span\_comparisons}, \texttt{Graph.\allowbreak{}flat\_of\_edgeComparisons}, \texttt{Graph.\allowbreak{}edgeComparison\_eq\_proj} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.6c}{}}T3.6c & \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}cycle\_eq\_proj\_filter}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}proj\_injective\_on}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}proj\_eq\_zero\_of\_support}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}lift\_apply\_of\_avoid} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.7}{}}T3.7 & \texttt{Graph.\allowbreak{}mem\_iff\_all\_fields\_vanish}, \texttt{Graph.\allowbreak{}torsion\_not\_detected} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.9}{}}T3.9 & \texttt{Graph.\allowbreak{}pathReadingM}, \texttt{Graph.\allowbreak{}eval\_of\_chain}, \texttt{Graph.\allowbreak{}strength\_of\_zero\_iff}, \texttt{Graph.\allowbreak{}monoid\_strength\_zero\_iff}, \texttt{SignedRecords.\allowbreak{}of\_eq\_of\_iff}, \texttt{SignedRecords.\allowbreak{}of\_injective\_iff\_cancel} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.10}{}}T3.10 & \texttt{Tower.\allowbreak{}Comparison}, \texttt{Tower.\allowbreak{}bd}, \texttt{Tower.\allowbreak{}comparison\_boundary\_mem\_ker}, \texttt{Tower.\allowbreak{}exists\_comparison\_of\_mem\_ker}, \texttt{Tower.\allowbreak{}range\_bd\_eq\_ker} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T3.11}{}}T3.11 & \texttt{Cut.\allowbreak{}divergence}, \texttt{Cut.\allowbreak{}inflow}, \texttt{Cut.\allowbreak{}outflow}, \texttt{Cut.\allowbreak{}sum\_divergence}, \texttt{Cut.\allowbreak{}inflow\_eq\_outflow} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.1}{}}T4.1 & \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}exact\_iff}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}proj}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}bd1\_proj} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.2}{}}T4.2 & \texttt{ring3}, \texttt{ringCycle\_closed}, \texttt{ringField\_period}, \texttt{ringField\_not\_label} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.3}{}}T4.3 & \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}exact\_of\_flat\_of\_span}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}flat\_extend}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}same\_on\_cycles\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.5a}{}}T4.5a & \texttt{Graph.\allowbreak{}strength\_vanishes\_on\_relations} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.5b}{}}T4.5b & \texttt{Graph.\allowbreak{}divisibility\_necessary}, \texttt{loop\_no\_relation}, \texttt{loop\_no\_integer\_potential}, \texttt{loop\_rational\_potential} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.5c}{}}T4.5c & \texttt{Graph.\allowbreak{}potential\_iff\_relations\_of\_divisible} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.6}{}}T4.6 & \texttt{IntegerPotentials.\allowbreak{}potential\_iff\_divisible\_general}, \texttt{IntegerPotentials.\allowbreak{}potential\_iff\_divisible}, \texttt{loop\_potential\_iff\_even} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.7}{}}T4.7 & \texttt{Graph.\allowbreak{}eval\_comp\_hom}, \texttt{Graph.\allowbreak{}d0\_comp\_hom}, \texttt{Graph.\allowbreak{}removable\_comp\_hom}, \texttt{Graph.\allowbreak{}eval\_mod\_eq\_zero\_iff}, \texttt{Graph.\allowbreak{}flat\_mod\_iff}, \texttt{two\_removable\_mod\_two} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T4.8}{}}T4.8 & \texttt{InfiniteExtension.\allowbreak{}finite\_part\_solvable}, \texttt{InfiniteExtension.\allowbreak{}no\_global\_potential} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T5.1}{}}T5.1 & \texttt{Graph.\allowbreak{}bdFace}, \texttt{Graph.\allowbreak{}bd1\_bdFace} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T5.3}{}}T5.3 & \texttt{Graph.\allowbreak{}coupling\_invariant\_iff\_conserved}, \texttt{Graph.\allowbreak{}coupling\_invariant\_of\_conserved}, \texttt{Graph.\allowbreak{}sourced\_iff}, \texttt{loop\_coupling\_determined\_by\_strength}, \texttt{loopJ\_not\_sourced} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T5.3p}{}}T5.3′ & \texttt{Graph.\allowbreak{}through\_strength\_iff\_flat\_vanish}, \texttt{Graph.\allowbreak{}through\_strength\_iff\_sourced}, \texttt{Graph.\allowbreak{}through\_strength\_iff\_torsion} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T5.4}{}}T5.4 & \texttt{Graph.\allowbreak{}sourced\_iff\_flat\_fields\_vanish}, \texttt{Graph.\allowbreak{}flat\_iff\_vanish\_on\_range}, \texttt{loop\_integer\_flat\_reads\_zero}, \texttt{loopJ\_not\_sourced} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T5.4b}{}}T5.4b & \texttt{Graph.\allowbreak{}integer\_undetected\_iff\_torsion}, \texttt{Graph.\allowbreak{}torsion\_not\_detected} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T5.5}{}}T5.5 & \texttt{operator\_conservation}, \texttt{commute\_of\_conservation}, \texttt{char\_two\_countermodel} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T5.6}{}}T5.6 & \texttt{Graph.\allowbreak{}totalOp}, \texttt{Graph.\allowbreak{}totalOp\_sq\_zero\_iff}, \texttt{Graph.\allowbreak{}d1\_d0}, \texttt{Graph.\allowbreak{}d2\_d1} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.1c}{}}T6.1c & \texttt{Steps.\allowbreak{}commuting\_steps\_action} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.1ip}{}}T6.1i′ & \texttt{nat\_congruence\_kinds}, \texttt{one\_step\_orbit\_kinds}, \texttt{congTest\_actEq} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.1ii}{}}T6.1ii & \texttt{Steps.\allowbreak{}steps\_action\_free}, \texttt{Steps.\allowbreak{}orbitEquivCosets}, \texttt{Steps.\allowbreak{}commute\_at\_iff\_commutator\_mem} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.1iip}{}}T6.1ii′ & \texttt{abelian\_on\_orbit\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.1iii}{}}T6.1iii & \texttt{Orbit.\allowbreak{}same\_iff\_sub\_mem\_returns}, \texttt{Orbit.\allowbreak{}returns}, \texttt{Orbit.\allowbreak{}orbitEquiv} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.2}{}}T6.2 & \texttt{Orbit.\allowbreak{}free\_iff\_returns\_eq\_bot}, \texttt{Orbit.\allowbreak{}same\_identifications\_iff}, \texttt{lattice\_steps} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.2c}{}}T6.2c & \texttt{lattice\_steps} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.3}{}}T6.3 & \texttt{quotient\_structure}, \texttt{stepMod3} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.4}{}}T6.4 & \texttt{LatticeField.\allowbreak{}strength\_of\_label}, \texttt{LatticeField.\allowbreak{}strength\_cyclic} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.4b}{}}T6.4b & \texttt{AllDegrees.\allowbreak{}dC}, \texttt{AllDegrees.\allowbreak{}dC\_dC}, \texttt{AllDegrees.\allowbreak{}sgn\_pair}, \texttt{AllDegrees.\allowbreak{}dC\_singleton}, \texttt{AllDegrees.\allowbreak{}dC\_pair}, \texttt{AllDegrees.\allowbreak{}dC\_pair\_eq\_strength} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.4c}{}}T6.4c & \texttt{relabel\_increment} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.5}{}}T6.5 & \texttt{LatticeField.\allowbreak{}strength}, \texttt{LatticeField.\allowbreak{}strength\_cyclic}, \texttt{LatticeField.\allowbreak{}strength\_relabel}, \texttt{LatticeField.\allowbreak{}source\_conserved}, \texttt{LatticeField.\allowbreak{}diff}, \texttt{LatticeField.\allowbreak{}diff\_comm}, \texttt{LatticeField.\allowbreak{}lattice\_identities} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.6a}{}}T6.6a & \texttt{Test.\allowbreak{}ElementaryFlat}, \texttt{Test.\allowbreak{}pathFrom\_perm}, \texttt{Test.\allowbreak{}elementaryFlat\_iff\_label}, \texttt{Test.\allowbreak{}strength\_zero\_of\_perm}, \texttt{Test.\allowbreak{}act\_comm\_of\_commute} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.6b}{}}T6.6b & \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}classification\_by\_periods}, \texttt{QuotientLattice.\allowbreak{}periods\_hom}, \texttt{QuotientLattice.\allowbreak{}periods\_realized}, \texttt{QuotientLattice.\allowbreak{}exact\_iff\_factors}, \texttt{QuotientLattice.\allowbreak{}same\_periods\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.6c}{}}T6.6c & \texttt{Marks.\allowbreak{}free\_lattice\_potential\_marks}, \texttt{Marks.\allowbreak{}potential\_of\_flat}, \texttt{Marks.\allowbreak{}primAlong\_diff}, \texttt{free\_lattice\_potential}, \texttt{eq\_of\_diff\_eq} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.6d}{}}T6.6d & \texttt{Marks.\allowbreak{}flat\_field\_periods\_marks}, \texttt{Marks.\allowbreak{}const\_of\_steps}, \texttt{flat\_field\_periods\_two\_marks}, \texttt{const\_of\_diff\_zero}, \texttt{QuotientLattice.\allowbreak{}exact\_iff\_factors}, \texttt{QuotientLattice.\allowbreak{}periods\_realized} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.8}{}}T6.8 & \texttt{AllDegrees.\allowbreak{}hC}, \texttt{AllDegrees.\allowbreak{}dC\_homotopy}, \texttt{AllDegrees.\allowbreak{}closed\_remainder}, \texttt{AllDegrees.\allowbreak{}dC\_sub}, \texttt{prim\_succ}, \texttt{free\_step\_strength}, \texttt{sum\_diff\_orbit}, \texttt{sum\_diff\_return}, \texttt{Marks.\allowbreak{}strength\_of\_closed}, \texttt{Marks.\allowbreak{}free\_lattice\_strength\_marks}, \texttt{AllDegrees.\allowbreak{}exact\_of\_closed}, \texttt{Marks.\allowbreak{}free\_lattice\_exact}, \texttt{Marks.\allowbreak{}diffHom}, \texttt{Marks.\allowbreak{}latticeGraph}, \texttt{Marks.\allowbreak{}square}, \texttt{Marks.\allowbreak{}lattice\_current\_sourced} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T6.9}{}}T6.9 & \texttt{Periods.\allowbreak{}Congruence}, \texttt{Periods.\allowbreak{}periodSubgroup}, \texttt{Periods.\allowbreak{}period\_well\_defined}, \texttt{Periods.\allowbreak{}period\_additive}, \texttt{Periods.\allowbreak{}period\_realized}, \texttt{transient\_congruence}, \texttt{transient\_not\_cancellative}, \texttt{transient\_period\_mem}, \texttt{RelationDescent.\allowbreak{}Gen}, \texttt{RelationDescent.\allowbreak{}read}, \texttt{RelationDescent.\allowbreak{}read\_eq\_of\_gen}, \texttt{RelationDescent.\allowbreak{}read\_eq\_iff}, \texttt{RelationDescent.\allowbreak{}exists\_count\_reading} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.1}{}}T7.1 & \texttt{Graph.\allowbreak{}SWalk.\allowbreak{}tr\_append}, \texttt{Graph.\allowbreak{}SWalk.\allowbreak{}tr\_reverse}, \texttt{Graph.\allowbreak{}tr\_reframe}, \texttt{Graph.\allowbreak{}W\_reframe} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.1b}{}}T7.1b & \texttt{Graph.\allowbreak{}W\_triple} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.2}{}}T7.2 & \texttt{Graph.\allowbreak{}flat\_iff}, \texttt{Graph.\allowbreak{}tr\_eq\_of\_loops\_trivial}, \texttt{diamond}, \texttt{diamondLoop\_tr}, \texttt{diamond\_not\_flat} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.3}{}}T7.3 & \texttt{comparison\_law}, \texttt{comparison\_law\_unique} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.4}{}}T7.4 & \texttt{Cube.\allowbreak{}faceLoop}, \texttt{Cube.\allowbreak{}cube\_closure}, \texttt{CubeComm.\allowbreak{}cube\_closure\_comm}, \texttt{Graph.\allowbreak{}flat\_iff\_edge\_comparisons}, \texttt{hol\_trivial\_of\_normal\_generators}, \texttt{Graph.\allowbreak{}loops}, \texttt{Graph.\allowbreak{}holonomy}, \texttt{Graph.\allowbreak{}holonomy\_trivial\_on\_iff}, \texttt{Graph.\allowbreak{}trivial\_of\_normalClosure\_top} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.4c}{}}T7.4c & \texttt{Graph.\allowbreak{}flat\_iff\_edge\_comparisons}, \texttt{hol\_trivial\_of\_normal\_generators}, \texttt{Graph.\allowbreak{}loops}, \texttt{Graph.\allowbreak{}holonomy}, \texttt{Graph.\allowbreak{}holonomy\_trivial\_on\_iff}, \texttt{Graph.\allowbreak{}trivial\_of\_normalClosure\_top} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.5}{}}T7.5 & \texttt{Graph.\allowbreak{}conj\_holonomy\_iff\_reframe}, \texttt{Graph.\allowbreak{}frame\_normal\_form}, \texttt{Graph.\allowbreak{}normal\_form\_tree\_edge}, \texttt{loopAside\_conjugate}, \texttt{loopAside\_not\_reframe}, \texttt{Graph.\allowbreak{}word}, \texttt{Graph.\allowbreak{}tr\_eq\_lift\_word}, \texttt{Graph.\allowbreak{}loopOf}, \texttt{Graph.\allowbreak{}holonomy\_loopOf}, \texttt{Graph.\allowbreak{}loops\_realized}, \texttt{Graph.\allowbreak{}holonomy\_factors}, \texttt{Graph.\allowbreak{}tr\_map} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.6a}{}}T7.6a & \texttt{Graph.\allowbreak{}tr\_of\_additive}, \texttt{Graph.\allowbreak{}W\_of\_additive}, \texttt{Graph.\allowbreak{}SWalk.\allowbreak{}chain} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.6b}{}}T7.6b & \texttt{twoLoops}, \texttt{twoLoops\_same\_chain}, \texttt{twoLoops\_comparison\_nontrivial} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.7}{}}T7.7 & \texttt{cshift\_comm}, \texttt{cdiff\_commutator}, \texttt{cdiff\_comm\_of\_flat}, \texttt{faceLoop} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T7.8}{}}T7.8 & \texttt{faceLoop\_eq\_one\_of\_cdiff\_comm}, \texttt{cdiff\_comm\_iff\_flat} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.1}{}}T8.1 & \texttt{Dynamics.\allowbreak{}action}, \texttt{Dynamics.\allowbreak{}action\_add\_smul}, \texttt{Dynamics.\allowbreak{}action\_add}, \texttt{Dynamics.\allowbreak{}Stationary}, \texttt{Dynamics.\allowbreak{}stationary\_iff\_minimum} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.2}{}}T8.2 & \texttt{Dynamics.\allowbreak{}action\_relabel}, \texttt{Dynamics.\allowbreak{}invariant\_iff\_conserved}, \texttt{Dynamics.\allowbreak{}conserved\_of\_stationary} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.3}{}}T8.3 & \texttt{Dynamics.\allowbreak{}source\_vanishes\_on\_radical}, \texttt{Dynamics.\allowbreak{}stationary\_unique}, \texttt{Dynamics.\allowbreak{}exists\_stationary\_iff}, \texttt{Dynamics.\allowbreak{}all\_conserved\_solvable\_iff}, \texttt{Dynamics.\allowbreak{}network\_all\_conserved\_solvable\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.3c}{}}T8.3c & \texttt{Dynamics.\allowbreak{}all\_conserved\_solvable\_iff}, \texttt{Dynamics.\allowbreak{}network\_all\_conserved\_solvable\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.4}{}}T8.4 & \texttt{Dynamics.\allowbreak{}lattice\_minimum\_iff}, \texttt{diag\_sublevel\_bounded}, \texttt{exists\_integer\_minimum\_diag}, \texttt{exists\_min\_through\_strength}, \texttt{exists\_min\_of\_finite\_sublevel}, \texttt{exists\_integer\_field\_minimum}, \texttt{exists\_integer\_minimum}, \texttt{Dynamics.\allowbreak{}no\_minimum\_of\_radical\_source}, \texttt{zero\_integer\_minimum}, \texttt{zero\_not\_stationary}, \texttt{third\_stationary}, \texttt{integer\_minimum\_not\_unique}, \texttt{DefiniteMinimum.\allowbreak{}coercive}, \texttt{DefiniteMinimum.\allowbreak{}sublevel\_bounded}, \texttt{DefiniteMinimum.\allowbreak{}exists\_integer\_minimum\_definite}, \texttt{DefiniteMinimum.\allowbreak{}exists\_integer\_minimum\_iff}, \texttt{DefiniteMinimum.\allowbreak{}source\_through\_strengths}, \texttt{DefiniteMinimum.\allowbreak{}add\_hom\_eq\_sum}, \texttt{DefiniteMinimum.\allowbreak{}int\_decomp} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.4b}{}}T8.4b & \texttt{diag\_sublevel\_bounded}, \texttt{exists\_integer\_minimum\_diag}, \texttt{exists\_min\_through\_strength}, \texttt{exists\_min\_of\_finite\_sublevel}, \texttt{exists\_integer\_field\_minimum}, \texttt{exists\_integer\_minimum}, \texttt{Dynamics.\allowbreak{}no\_minimum\_of\_radical\_source}, \texttt{zero\_integer\_minimum}, \texttt{zero\_not\_stationary}, \texttt{third\_stationary}, \texttt{integer\_minimum\_not\_unique}, \texttt{DefiniteMinimum.\allowbreak{}coercive}, \texttt{DefiniteMinimum.\allowbreak{}sublevel\_bounded}, \texttt{DefiniteMinimum.\allowbreak{}exists\_integer\_minimum\_definite} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.4c}{}}T8.4c & \texttt{DefiniteMinimum.\allowbreak{}exists\_integer\_minimum\_iff}, \texttt{DefiniteMinimum.\allowbreak{}source\_through\_strengths}, \texttt{DefiniteMinimum.\allowbreak{}add\_hom\_eq\_sum}, \texttt{DefiniteMinimum.\allowbreak{}int\_decomp} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.5}{}}T8.5 & \texttt{Supplements.\allowbreak{}sum\_forward\_diff\_adjoint} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T8.I}{}}T8.I & \texttt{Dynamics.\allowbreak{}networkResponse}, \texttt{Dynamics.\allowbreak{}networkResponse\_symm}, \texttt{Dynamics.\allowbreak{}networkResponse\_relabel}, \texttt{Dynamics.\allowbreak{}network\_invariant\_iff\_conserved}, \texttt{Dynamics.\allowbreak{}network\_strength\_unique} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T9.1}{}}T9.1 & \texttt{PortTable.\allowbreak{}port\_mul\_same}, \texttt{PortTable.\allowbreak{}port\_mul\_of\_ne}, \texttt{port2}, \texttt{Graph.\allowbreak{}ports\_iff\_loops\_trivial}, \texttt{Ports.\allowbreak{}ports\_hom} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T9.2}{}}T9.2 & \texttt{Ports.\allowbreak{}portMap}, \texttt{Ports.\allowbreak{}portMap\_mul}, \texttt{Ports.\allowbreak{}ports\_hom}, \texttt{Ports.\allowbreak{}ports\_hom\_unique}, \texttt{Ports.\allowbreak{}single\_table} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T9.2b}{}}T9.2b & \texttt{Ports.\allowbreak{}hom\_injective\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T9.3a}{}}T9.3a & \texttt{Supplements.\allowbreak{}gaussian\_hom} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T9.4}{}}T9.4 & \texttt{CyclicReading.\allowbreak{}cyclic\_reading\_unique}, \texttt{CyclicReading.\allowbreak{}cyclic\_single\_of\_ne}, \texttt{CyclicReading.\allowbreak{}cyclic\_single\_diag}, \texttt{CyclicReading.\allowbreak{}cyclic\_reading\_exists}, \texttt{CyclicReading.\allowbreak{}trace\_conjTranspose\_mul\_self}, \texttt{CyclicReading.\allowbreak{}trace\_conjTranspose\_mul\_self\_re\_nonneg}, \texttt{CyclicReading.\allowbreak{}trace\_conjTranspose\_mul\_self\_eq\_zero\_iff}, \texttt{skewReading} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T9.6}{}}T9.6 & \texttt{Graph.\allowbreak{}ports\_iff\_loops\_trivial}, \texttt{Graph.\allowbreak{}endpoints\_iff\_loops\_trivial}, \texttt{Graph.\allowbreak{}flat\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T10.1}{}}T10.1 & \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}invariant\_reading\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T10.2}{}}T10.2 & \texttt{DistanceGeometry.\allowbreak{}readingDist}, \texttt{DistanceGeometry.\allowbreak{}readingDist\_sq}, \texttt{DistanceGeometry.\allowbreak{}readingDist\_triangle}, \texttt{DistanceGeometry.\allowbreak{}readingDist\_eq\_zero\_iff}, \texttt{DistanceGeometry.\allowbreak{}readingDist\_shift}, \texttt{Graph.\allowbreak{}reachDist}, \texttt{Graph.\allowbreak{}reachDist\_triangle}, \texttt{ring\_reach\_ab}, \texttt{ring\_reach\_ba}, \texttt{ring\_reach\_not\_symmetric}, \texttt{Graph.\allowbreak{}Path.\allowbreak{}length\_append}, \texttt{Graph.\allowbreak{}reach\_triangle} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T10.2b}{}}T10.2b & \texttt{Graph.\allowbreak{}reachDist}, \texttt{Graph.\allowbreak{}reachDist\_triangle}, \texttt{ring\_reach\_ab}, \texttt{ring\_reach\_ba}, \texttt{ring\_reach\_not\_symmetric}, \texttt{Graph.\allowbreak{}Path.\allowbreak{}length\_append}, \texttt{Graph.\allowbreak{}reach\_triangle} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T10.3}{}}T10.3 & \texttt{Gram.\allowbreak{}gram\_eq\_polarization}, \texttt{Gram.\allowbreak{}gram\_quadratic\_nonneg}, \texttt{Gram.\allowbreak{}gram\_rank\_le}, \texttt{Gram.\allowbreak{}gram\_converse}, \texttt{Gram.\allowbreak{}gram\_factorization}, \texttt{Gram.\allowbreak{}gram\_rank\_factorization}, \texttt{Gram.\allowbreak{}gram\_coordinates\_ge\_rank} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T10.6}{}}T10.6 & \texttt{Blocks.\allowbreak{}kernel}, \texttt{Blocks.\allowbreak{}energy}, \texttt{Blocks.\allowbreak{}energy\_eq}, \texttt{Blocks.\allowbreak{}energy\_pair} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T11.1}{}}T11.1 & \texttt{Graph.\allowbreak{}tr\_of\_additive}, \texttt{Graph.\allowbreak{}W\_of\_additive}, \texttt{phase\_eq\_iff}, \texttt{phase\_trivial\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T11.2}{}}T11.2 & \texttt{Graph.\allowbreak{}Parallel}, \texttt{Graph.\allowbreak{}parallel\_along}, \texttt{Graph.\allowbreak{}parallel\_iff\_fixed}, \texttt{Graph.\allowbreak{}parallel\_of\_fixed}, \texttt{Graph.\allowbreak{}parallel\_unique}, \texttt{energy\_zero\_iff}, \texttt{ringTransport}, \texttt{ringLoop\_tr}, \texttt{ring\_no\_parallel} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T11.4}{}}T11.4 & \texttt{Configuration.\allowbreak{}shift}, \texttt{Configuration.\allowbreak{}phaseOp}, \texttt{Configuration.\allowbreak{}phaseOp\_shift}, \texttt{Configuration.\allowbreak{}phaseOp\_shift\_of\_reading\_zero}, \texttt{Configuration.\allowbreak{}shift\_comm}, \texttt{Configuration.\allowbreak{}shift\_add}, \texttt{Configuration.\allowbreak{}phaseOp\_comm}, \texttt{Configuration.\allowbreak{}invariantSum}, \texttt{Configuration.\allowbreak{}shift\_invariantSum}, \texttt{Configuration.\allowbreak{}invariantSum\_sq}, \texttt{CycleSpectrum.\allowbreak{}two\_sub\_eq\_mul}, \texttt{CycleSpectrum.\allowbreak{}two\_sub\_nonneg} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T12.1}{}}T12.1 & \texttt{Scale.\allowbreak{}Match}, \texttt{Scale.\allowbreak{}match\_zero}, \texttt{Scale.\allowbreak{}match\_add} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T12.2}{}}T12.2 & \texttt{Scale.\allowbreak{}match\_comp}, \texttt{scale\_outer\_match}, \texttt{scale\_no\_intermediate} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T12.3a}{}}T12.3a & \texttt{Scale.\allowbreak{}match\_iff\_readings}, \texttt{Scale.\allowbreak{}reading\_match} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T12.3b}{}}T12.3b & \texttt{prime\_batch\_irreducible}, \texttt{exists\_prime\_batch}, \texttt{Scale.\allowbreak{}match\_return}, \texttt{Scale.\allowbreak{}euclid\_step}, \texttt{Scale.\allowbreak{}commensurable\_iff}, \texttt{Scale.\allowbreak{}no\_match\_of\_irrational} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T12.4}{}}T12.4 & \texttt{Scale.\allowbreak{}match\_increment}, \texttt{Scale.\allowbreak{}matched\_pairs\_rank\_one}, \texttt{Scale.\allowbreak{}match\_counts\_of\_increments} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T12.5}{}}T12.5 & \texttt{Scale.\allowbreak{}match\_sub}, \texttt{Scale.\allowbreak{}nat\_multiples}, \texttt{Scale.\allowbreak{}matched\_ray} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T12.6}{}}T12.6 & \texttt{Manuscript.\allowbreak{}SA3\_08}, \texttt{Manuscript.\allowbreak{}SA3\_10} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.1}{}}T13.1 & \texttt{Graph.\allowbreak{}strengthSWalk}, \texttt{Graph.\allowbreak{}strength\_swalk\_relabel}, \texttt{Graph.\allowbreak{}phase\_comparison}, \texttt{Graph.\allowbreak{}phase\_comparison\_relabel}, \texttt{Graph.\allowbreak{}phase\_comparison\_eq\_iff}, \texttt{Graph.\allowbreak{}phase\_comparison\_faithful}, \texttt{Graph.\allowbreak{}bd1\_swalk\_chain}, \texttt{Scale.\allowbreak{}translation\_match\_iff}, \texttt{Scale.\allowbreak{}multiples\_solve}, \texttt{Scale.\allowbreak{}translation\_match\_iff\_multiple} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.1b}{}}T13.1b & \texttt{Scale.\allowbreak{}translation\_match\_iff}, \texttt{Scale.\allowbreak{}multiples\_solve}, \texttt{Scale.\allowbreak{}translation\_match\_iff\_multiple} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.2}{}}T13.2 & \texttt{Descent.\allowbreak{}descent\_iff}, \texttt{Descent.\allowbreak{}descent\_iterate}, \texttt{Descent.\allowbreak{}readings\_correspond\_iff} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.3b}{}}T13.3b & \texttt{JointMatrix.\allowbreak{}state\_scale\_invariant}, \texttt{JointMatrix.\allowbreak{}state\_of\_shape}, \texttt{JointMatrix.\allowbreak{}shape\_of\_state} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.4}{}}T13.4 & \texttt{square}, \texttt{square\_strength}, \texttt{square\_phase}, \texttt{square\_phase\_one\_eq\_five}, \texttt{square\_phase\_zero\_ne\_one} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.5}{}}T13.5 & \texttt{CycleSpectrum.\allowbreak{}cycleOp}, \texttt{CycleSpectrum.\allowbreak{}mode}, \texttt{CycleSpectrum.\allowbreak{}cycle\_eigen}, \texttt{CycleSpectrum.\allowbreak{}cycle\_zero\_mode\_iff}, \texttt{CycleSpectrum.\allowbreak{}total\_transport\_shift}, \texttt{CycleSpectrum.\allowbreak{}eigenvalue\_shift}, \texttt{CycleSpectrum.\allowbreak{}geom\_sum\_root\_eq\_zero}, \texttt{CycleSpectrum.\allowbreak{}modes\_orthogonal}, \texttt{CycleSpectrum.\allowbreak{}modes\_complete}, \texttt{SymbolBound.\allowbreak{}symbol\_bound}, \texttt{SymbolBound.\allowbreak{}cos\_upper}, \texttt{SymbolBound.\allowbreak{}sin\_lower}, \texttt{CycleSpectrum.\allowbreak{}no\_zero\_mode} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.5c}{}}T13.5c & \texttt{CycleSpectrum.\allowbreak{}geom\_sum\_root\_eq\_zero}, \texttt{CycleSpectrum.\allowbreak{}modes\_orthogonal}, \texttt{CycleSpectrum.\allowbreak{}modes\_complete}, \texttt{SymbolBound.\allowbreak{}symbol\_bound}, \texttt{SymbolBound.\allowbreak{}cos\_upper}, \texttt{SymbolBound.\allowbreak{}sin\_lower} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.5d}{}}T13.5d & \texttt{CycleSpectrum.\allowbreak{}no\_zero\_mode} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.6}{}}T13.6 & \texttt{JointMatrix.\allowbreak{}hs\_conj\_invariant} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.6b}{}}T13.6b & \texttt{JointMatrix.\allowbreak{}mismatch\_frame}, \texttt{JointMatrix.\allowbreak{}mismatch\_frame\_reading} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T13.8}{}}T13.8 & \texttt{Marks.\allowbreak{}strength}, \texttt{Marks.\allowbreak{}faceSqDist}, \texttt{Marks.\allowbreak{}loopPhase}, \texttt{Marks.\allowbreak{}loopPhase\_eq}, \texttt{Marks.\allowbreak{}outputs\_of\_strength}, \texttt{Marks.\allowbreak{}outputs\_relabel}, \texttt{Marks.\allowbreak{}strength\_relabel} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T14.3}{}}T14.3 & \texttt{Independence.\allowbreak{}InstanceOne}, \texttt{Independence.\allowbreak{}InstanceTwo}, \texttt{Independence.\allowbreak{}independent\_instances}, \texttt{Independence.\allowbreak{}model\_one}, \texttt{Independence.\allowbreak{}model\_swap}, \texttt{Independence.\allowbreak{}model\_reset}, \texttt{Independence.\allowbreak{}model\_swap\_reset} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T14.4}{}}T14.4 & \texttt{quadratic\_real\_root\_iff}, \texttt{quadratic\_unique\_of\_disc\_zero} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.T15.3}{}}T15.3 & \texttt{Test.\allowbreak{}FutEqUpTo}, \texttt{Test.\allowbreak{}certified}, \texttt{Test.\allowbreak{}exists\_stable}, \texttt{Test.\allowbreak{}futEqUpTo\_card\_iff}, \texttt{twoStep\_upTo\_zero}, \texttt{twoStep\_not\_futEq}, \texttt{reset\_stable} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.MT-Ip}{}}MT-I′ & \texttt{Graph.\allowbreak{}main\_theorem\_field\_unified}, \texttt{Graph.\allowbreak{}Rooted.\allowbreak{}strength\_iff\_extends\_to\_cycles} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.MT-Ipp}{}}MT-I″ & \texttt{Test.\allowbreak{}main\_theorem\_field\_valid}, \texttt{Test.\allowbreak{}validGraph}, \texttt{Test.\allowbreak{}validGraphRooted} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.MT-II}{}}MT-II & \texttt{main\_theorem\_integers\_orbit}, \texttt{main\_theorem\_integers} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.MT-IIp}{}}MT-II′ & \texttt{main\_theorem\_integers\_steps} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.MT-III}{}}MT-III & \texttt{main\_theorem\_realizations} \\\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.MT-IIIp}{}}MT-III′ & \texttt{main\_theorem\_realizations\_scale} \\*\addlinespace[3pt]
\leavevmode\raisebox{1.6ex}[0pt][0pt]{\hypertarget{id.MT-IIIpp}{}}MT-III″ & \texttt{main\_theorem\_realizations\_states} \\
\end{longtable}}

\addtocontents{toc}{\protect\addvspace{6pt}}
\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}

The contribution of AI systems to this work is stated in the section ``Statement on the use of AI''. The author takes responsibility for the content.

\section*{Data and code availability}
\addcontentsline{toc}{section}{Data and code availability}

No experimental or observational data were used or produced. The Lean 4 sources of the formal statements (the libraries \texttt{ArithmeticField} and \texttt{ArithmeticFieldTest} of the package in the folder \texttt{lean/}) and the programs of the computations with their stored outputs (folder \texttt{arithmetic-field-theory/computations/}) are available in the repository of this work: \url{https://github.com/abstract-physics/abstract-physics}.

\Needspace{6\baselineskip}

\end{document}